\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Clop}{\operatorname{Clop}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Grothendieck's henselian comparison question\thanks{AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode; abstract, opening and closing note rewritten by Claude Fable~5.2 (Anthropic) at effort max. The closing note identifies the dated mathematical and editorial checks. No human has checked this text. To the extent that any rights exist in our text, they are dedicated to the public domain under CC0~1.0.}\\
\large Proper horizontal components and finite covers of a doubled scheme}
\author{}
\date{5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $Z\hookrightarrow X$ be a closed immersion along which the sections of
every \'etale sheaf restrict bijectively. Remark XII.6.13 of SGA~4 asks
whether torsion \'etale cohomology then restricts isomorphically.
It does, for all torsion sheaves of spaces, if $X$ is separated of finite
type over a Noetherian ring $A$ and $Z$ is the closed fibre defined by an
ideal $I$ of $A$: the horizontal components of $X$ are then proper over the
henselization of $(A,I)$, and for henselian $(A,I)$ the hypothesis says
that every closed point of $X$ lies in $Z$.
In general it does not: a double constructed from Nagata's corrected
example has trivial \'etale fundamental group, while that of its closed
divisor, for which the hypothesis holds, maps split-surjectively
onto $\widehat{\ZZ}$. We determine the finite covers of the divisor by the
clopen partitions of the overlap. An explicit normal local domain of dimension
two, with exactly two height-one primes and a fraction field obtained by
inverting one element, gives a second counterexample.
For a quasi-compact scheme with affine diagonal covered by $r$ affine
opens, the hypothesis reduces full torsion comparison to surjectivity for
constructible torsion sheaves in degrees $1,\ldots,r-1$; for Noetherian
schemes it suffices to test constant cyclic coefficients on integral
finite schemes generically \'etale over their reduced closed images, in
the same degrees.
GPT-6 Astra (OpenAI), ChatGPT Pro mode, produced the mathematics and text
and checked them in separate instances;
Claude Opus~5.5 (Anthropic) at effort max checked the first public version;
Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract and opening.
No human has checked the paper.
\end{abstract}

\section{The question and the two conclusions}

Let $i:Z\hookrightarrow X$ be a closed immersion of schemes such that
restriction of sections from $X$ to $Z$ is bijective for every \'etale
sheaf of sets on $X$; this is the condition $(H_0)$ below. Remark 6.13 of
Artin's Expos\'e~XII of SGA~4 asks whether restriction is then an
isomorphism on the cohomology of every torsion sheaf in every degree
\citep[pp.~123--125]{SGA4}. The answer is yes when $X$ is separated of
finite type over a Noetherian ring and $Z$ is the closed fibre defined by
an ideal of that ring
(Theorem~\ref{theorem-noetherian-henselian-comparison}). It is no in
general: Theorem~\ref{theorem-torsion-comparison-counterexample} gives a
normal integral scheme $X$ with trivial \'etale fundamental group and a
principal effective Cartier divisor $Z$ in it, satisfying $(H_0)$, with
$H^1(Z,\underline{\ZZ/n\ZZ})\ne0$ for every $n>1$.

The question goes back to Grothendieck's Montpellier list of problems of
1964, which asks when a
closed immersion preserves cohomology and whether comparison in degree
zero suffices \citep[cote~66, scan~004, subject~21]{Grothendieck66}.
The editorial footnote to 6.7 in Expos\'e~XII attributes the insertion of
6.13 to an unnamed collaborator. The corresponding question for extension
of finite \'etale covers occurs already in EGA~IV, 18.5.16(i)
\citep{EGAIV}; K.~\v{C}esnavi\v{c}ius raised it again in
\citep{Cesnavicius2013}. Both questions concern a closed immersion.
The schemes in the counterexample below are connected,
and even cyclic covers fail to extend.

For a closed immersion $i:Z\hookrightarrow X$, write $(H_0)$ for
\[
 \Gamma(X,\mathcal F)\longrightarrow
 \Gamma(Z,i^{-1}\mathcal F)\quad\hbox{being bijective for every
 sheaf of sets }\mathcal F\hbox{ on }X_{\et}.
 \tag{$H_0$}
\]
All sheaf inverse images in this paper are inverse images on the
small \'etale sites. For an abelian sheaf they are not tensor products
with $\OO_Z$. We write $H^q(X,\mathcal F)$ for \'etale cohomology.
A torsion sheaf is allowed to have no single integer annihilating all
of its sections.

A ring pair $(A,I)$ is henselian if $I$ is contained in the Jacobson
radical and every coprime factorization of a monic polynomial modulo
$I$ lifts to $A$. The usual equivalent idempotent and \'etale-section
criteria will also be used.
A strictly local scheme is the spectrum of a henselian local ring
with separably closed residue field.

A torsion sheaf of spaces means a truncated \'etale sheaf which is a
filtered colimit of constructible sheaves with $\pi$-finite stalks
\citep[Definition~1.9]{HHW2024}. A $\pi$-finite space has finitely many
components and finite homotopy groups, vanishing in sufficiently high degrees.

\begin{maintheorem}[Comparison for finite-type schemes]
\label{theorem-noetherian-henselian-comparison}
Let $A$ be a Noetherian ring, $I$ an ideal, and $X$ a separated scheme
of finite type over $A$. Write $i:Z=X\times_A A/I\hookrightarrow X$.
Suppose $(X,Z)$ satisfies $(H_0)$. Equivalently when $(A,I)$ is
henselian, suppose that every closed point of $X$ belongs to $Z$.
For every torsion sheaf of spaces $E$ on $X$, restriction is an equivalence
\[
 \Gamma_{\et}(X,E)\simeq\Gamma_{\et}(Z,i^{-1}E).
\]
In particular the profinite \'etale homotopy types agree, and
$H^q(X,\mathcal F)\to H^q(Z,i^{-1}\mathcal F)$ is an isomorphism
for every torsion abelian sheaf $\mathcal F$ and every $q\ge0$.
The reduced closure of $X\setminus Z$ is proper over the henselization
of $(A,I)$ via the canonical factorization of the structure map.
\end{maintheorem}

The hypothesis does not require $X$ to be flat or proper. It also does
not require $A$ to be local, excellent, catenary or of bounded
dimension. The geometric statement proved below is stronger than the
cohomological reduction needs: every integral horizontal component
is proper over the henselized base. Here horizontal means that its generic point is
outside the closed fibre defined by $I$.

\begin{corollary}[The closed-point criterion]
\label{corollary-closed-point-criterion}
Let $(A,I)$ be a Noetherian henselian pair, let $X$ be separated
and of finite type over $A$, and put $Z=X\times_A A/I$.
The following are equivalent:
$(X,Z)$ satisfies $(H_0)$; every closed point of $X$ lies in $Z$;
and restriction is an isomorphism in every degree for every torsion
abelian \'etale sheaf on $X$.
\end{corollary}

\begin{maintheorem}[Failure for general henselian scheme pairs]
\label{theorem-torsion-comparison-counterexample}
There are a normal integral quasi-compact quasi-separated scheme $X$
and a principal effective Cartier divisor $i:Z\hookrightarrow X$
satisfying $(H_0)$ such that,
for every integer $n>1$,
\[
 H^1(X,\underline{\ZZ/n\ZZ})=0,\qquad
 H^1(Z,\underline{\ZZ/n\ZZ})\ne0.
\]
In fact $\ZZ/n\ZZ$ is a direct summand of the second group.
Moreover $\pi_1^{\et}(X)=1$, and $\pi_1^{\et}(Z)$ admits a split surjection onto $\widehat{\ZZ}$. The scheme $X$ can be chosen to be the union of two strictly henselian
affine schemes along a principal affine open. It is nonseparated
and non-Noetherian.
\end{maintheorem}

Thus even universal comparison of sections does not force higher
torsion comparison for arbitrary schemes. This is the unrestricted
scheme-pair question; it does not contradict Gabber's affine theorem
or Theorem~A. The theorem also distinguishes the role of the coefficients
from the role of the geometry: failure already occurs for the smallest
nonzero constant cyclic coefficient group.

Gabber and Huber proved torsion comparison for affine henselian pairs
\citep[Section~59.82, Theorem~09ZI]{Stacks}. Pippi's proper case over a Noetherian ring
factors the structure map through the henselization of the base
\citep[Lemmas~7--8, Corollary~1 and Theorem~3]{Pippi2017}.
Haine, Holzschuh and Wolf establish the comparison of section spaces
for a proper scheme over a henselian pair
\citep[Corollary~2.34]{HHW2024}. We use their proper results twice:
on the horizontal part of $X$, and in their geometric-point form to
glue the closed pieces of $X$.

The abelian result over a henselian base and the two-branch construction
are Theorems A and B of \citep{Previous}; their proofs are included here.
This is version~3 of hexagon:2612.00026, following its separately prepared version~2. It extends comparison to the nonhenselian base under
$(H_0)$, and to torsion spaces on a possibly nonproper scheme.
Proposition~\ref{proposition-henselian-double-finite-covers} identifies the whole
fundamental group of the closed double and gives the obstruction to
extending finite covers. The computation uses the usual descent of
finite \'etale covers on an open covering.

\section{Proof overview}

The proof of Theorem~A is geometric before it is cohomological.
Compactify an integral horizontal component. A boundary point lies
above the closed fibre. A one-dimensional local quotient through that
point can avoid both the boundary equation and a nonzero element of
$I$. Its closure in the compactification is proper, and its closed
fibre has that boundary point as an isolated point. Henselian
connectedness forces this to be the entire closed fibre. The part
inside $X$ is then a nonempty closed subset disjoint from $Z$, contrary
to the closed-point hypothesis. Thus the horizontal part is proper.
The scheme is the union of that proper part and $Z$; an exact
closed-cover sequence reduces comparison to the proper theorem.
No dimension formula or finite normalization enters this argument.

For a general base the degree-zero hypothesis first lifts the structure
map to its henselization. For sheaves of spaces the closed-cover
sequence becomes a homotopy pullback. Its validity can be checked at
geometric points because the sheaves are truncated.

For example, let $R$ be a henselian discrete valuation ring with residue
field $k$, and let $p$ be a $k$-point of $\mathbf P^1_k$. Inside
$\mathbf P^1_R\times_R\mathbf A^1_R$ take the closed union
\[
 X=(\mathbf P^1_R\times\{0\})\ \cup\ (\{p\}\times\mathbf A^1_k).
\]
Its horizontal component is proper. Every point of it over the generic
point of $R$ has a specialization in the special fibre, since the
closure of the point is proper and its image in $\Spec R$ is closed.
The other component is vertical. The closed-point criterion therefore
applies, although $X$ contains the closed nonproper curve
$\mathbf A^1_k$ and the closed nonaffine scheme $\mathbf P^1_R$.
Here $Z$ is a projective line and an affine line meeting at a single
point, and the theorem recovers its profinite homotopy type from $X$.

For Theorem~B, start with Nagata's corrected local normal
nonvaluation ring. Two fractions, each incomparable with its inverse
in that ring, have product in the maximal ideal. Their graph closure
has a special fibre consisting of two projective lines. Finite
birational approximations to its normalization have connected special
fibres, so the two branches have a common specialization in the
normalization. At that point a principal punctured closed fibre is
disconnected. Strict henselization preserves the two pieces.

Double the resulting local spectrum along this punctured open.
Sections on a strictly local chart are determined by its closed
geometric stalk. Equality on the closed overlap forces equality on
the entire overlap, giving $(H_0)$. The overlap itself is integral,
whereas its closed fibre is disconnected. The two Mayer--Vietoris
sequences turn exactly this difference into the failure of $H^1$.

\section{Known comparison results in the forms used}

This section fixes the established comparison theorems and records
the short deductions needed to apply them to the present pairs.
For a scheme $T$, $\Clop(T)$ denotes its set of open-and-closed subsets.

\begin{proposition}[The affine theorem and the geometric criterion]
\label{proposition-known-henselian-criteria}
For a ring $A$ and an ideal $I$, the pair
$(\Spec A,\Spec(A/I))$ satisfies $(H_0)$ if and only if $(A,I)$
is henselian. In this case restriction is an isomorphism on all
torsion abelian \'etale cohomology groups. This applies in particular
to an $I$-adically complete separated ring and to the henselization
of a ring along an ideal.
For every quasi-compact quasi-separated closed pair, $(H_0)$ may be replaced by bijectivity
on sections for every torsion abelian sheaf; it even suffices to
test every sheaf of $\mathbf F_2$-vector spaces.

For a quasi-compact quasi-separated scheme $X$, a closed pair
$(X,Z)$ satisfies $(H_0)$ if and only if
\[
 \Clop(Y)\longrightarrow\Clop(Y\times_X Z)
\]
is bijective for every finite morphism $Y\to X$. Under these
conditions the ring pair
\[
 \left(\Gamma(X,\OO_X),
 \ker\bigl[\Gamma(X,\OO_X)\to\Gamma(Z,\OO_Z)\bigr]\right)
\]
is henselian.
\end{proposition}
\begin{proof}
Henselianity implies $(H_0)$ by \citet[Tag~09ZH]{Stacks};
the torsion conclusion is Gabber's theorem,
\citet[Tag~09ZI]{Stacks}. Conversely $(H_0)$ applied to representable
\'etale sheaves gives the \'etale-section lifting criterion for
a henselian pair, \citet[Tag~09XI]{Stacks}.
The complete and henselized cases are the known
\citet[Tags~0ALJ, 0A02 and~0AGU]{Stacks} constructions.
The geometric equivalence is \citet[Proposition~5.4 and
Definition~5.5]{HallRydh2023}, and the assertion about global sections
is \citet[Lemma~8]{Pippi2017}. These are applications with exactly
the hypotheses in the cited statements.
In SGA~4, XII, 6.5(i) b$'$, p.~103, the two schemes in the printed
description of the clopen map are interchanged: it is inverse image
from $Y$ to $Y\times_X Z$. The component map goes in the opposite
direction in b$''$, p.~104. This follows from the maps themselves.
For the torsion test on a quasi-compact quasi-separated pair, apply it to
$f_*\underline{\mathbf F_2}$ for each finite map
$f:Y\to X$. Finite pushforward commutes with base change
\citep[Tag~0959]{Stacks}, and sections of the constant two-element
sheaf correspond to clopen subsets. The test therefore gives
the finite-clopen criterion, hence $(H_0)$. The reverse implication
follows by forgetting the group structure.
\end{proof}

\begin{proposition}[Proper comparison over a henselian ring pair]
\label{proposition-proper-henselian-comparison}
Let $(A,I)$ be a henselian ring pair and let $Y$ be proper over $A$.
Put $Y_0=Y\times_A A/I$. Then $(Y,Y_0)$ satisfies $(H_0)$.
Restriction is an isomorphism on cohomology for every torsion
abelian \'etale sheaf and in every degree.
\end{proposition}
\begin{proof}
The assertion $(H_0)$ is precisely \citet[Tag~0A0C]{Stacks}.
The cohomological assertion is the abelian case of
\citet[Corollary~2.34]{HHW2024}, which allows any henselian
ring pair and proper scheme over it. More explicitly, apply
that theorem to the Eilenberg--MacLane sheaf $K(\mathcal F,q)$.
Every torsion abelian sheaf on a quasi-compact quasi-separated
scheme is a filtered colimit of constructible abelian sheaves
\citep[Tag~03SA]{Stacks}; their stalks are finite torsion groups.
The functor $K(-,q)$ commutes with filtered colimits: its standard
simplicial abelian group uses finite products in each simplicial degree,
and sheafification preserves colimits. Thus $K(\mathcal F,q)$ is
a torsion sheaf of spaces in the sense of their Definition~1.9.
Taking connected components of the equivalence of section
spaces gives the stated cohomology isomorphism. This includes
torsion sheaves without a uniform annihilator.
\end{proof}

\begin{proposition}[Pippi's proper-pair theorem]
\label{proposition-pippi-proper-pair}
Let $A$ be Noetherian, let $I\subset A$ be an ideal, and let
$X$ be proper over $A$. Put $Z=X\times_A A/I$.
If $(X,Z)$ satisfies $(H_0)$, then restriction is an isomorphism
on all torsion abelian \'etale cohomology groups. No henselian
hypothesis on the original pair $(A,I)$ is required.
\end{proposition}
\begin{proof}
By Proposition~\ref{proposition-known-henselian-criteria},
$(X,Z)$ is a henselian couple in Pippi's terminology.
By \citet[Corollary~1]{Pippi2017}, the map $X\to\Spec A$
factors as a proper map to the henselization $(A^h,I^h)$ of $(A,I)$,
with $Z$ as its closed fibre. Apply the proper henselian-pair comparison
of \citet[Corollary~2.34(1), p.~24, published version]{HHW2024}
to the torsion Eilenberg--Mac Lane sheaves of the coefficient sheaf.
This gives the asserted isomorphism in every degree. The classical
input is Gabber's \S5, Corollary~1 \citep{Gabber1994}, as identified
by Pippi's Remark~3 together with his Theorem~1 and by the proof of
the cited Haine--Holzschuh--Wolf corollary.
\end{proof}

\begin{corollary}[Proper or affine closed fibre]
\label{corollary-proper-or-affine-closed-fibre}
Let $(X,Z)$ satisfy $(H_0)$.
\begin{enumerate}
\item If $X$ is separated and of finite type over a henselian
pair $(A,I)$, if $Z=X\times_A A/I$, and if $Z$ is proper over
$A/I$, then $X$ is proper over $A$ and all torsion comparisons
are isomorphisms.
\item If $X$ is quasi-separated and $Z$ is affine, then $X$ is
affine. Consequently all torsion comparisons are isomorphisms.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1), \citet[Tag~0CT9]{Stacks} gives an open-and-closed
subscheme $W\subset X$, proper over $A$, whose closed fibre is
$Z$. The open immersion $W\hookrightarrow X$ has a section over
$Z$. Condition $(H_0)$ extends it to a section over $X$, forcing
$W=X$. Proposition~\ref{proposition-proper-henselian-comparison}
then applies.

For (2), \citet[Theorem~1.2]{AHHR2024}, applied to the identity
$Z\to Z$, gives an affine scheme $W$ and an \'etale map
$W\to X$ inducing an isomorphism over $Z$. It has a section
over $Z$, and $(H_0)$ extends that section to $X$.
The map $W\to X$ is separated: its diagonal is the pullback
to $W\times_XW$ of the closed absolute diagonal of the affine
scheme $W$. Its section is therefore a closed immersion
$X\hookrightarrow W$. A closed subscheme of an affine scheme
is affine, and the affine assertion of
Proposition~\ref{proposition-known-henselian-criteria} finishes.
\end{proof}

\section{Closed points force horizontal properness}

We prove the local curve lemma and use it to remove every boundary
point of an integral horizontal component.

\begin{lemma}[A local curve avoiding an equation]
\label{lemma-local-curve-avoidance}
Let $(B,\mathfrak m)$ be a Noetherian local domain and let
$0\ne h\in\mathfrak m$. There is a prime $\mathfrak p\subset B$
such that $h\notin\mathfrak p$,
$\dim(B/\mathfrak p)=1$, and
$\sqrt{\mathfrak p+(h)}=\mathfrak m$.
\end{lemma}
\begin{proof}
Put $d=\dim B$, which is finite for a Noetherian local ring
\citep[Tag~00KQ]{Stacks}. Since $B$ is a domain and $h\ne0$,
every chain in $B/(h)$ can be lengthened by the zero prime in
$B$. Hence $\dim B/(h)\leq d-1$. Choose at most $d-1$
elements $x_1,\ldots,x_r$ whose images form a system of
parameters of $B/(h)$. Thus
$\sqrt{(x_1,\ldots,x_r,h)}=\mathfrak m$.
Let $\mathfrak p$ be a minimal prime over $(x_1,\ldots,x_r)$.
The height theorem \citep[Tag~0BBZ]{Stacks} gives
$\operatorname{ht}\mathfrak p\leq r\leq d-1$, so
$\mathfrak p\ne\mathfrak m$. If $h$ belonged to $\mathfrak p$,
the displayed radical equality would imply
$\mathfrak p=\mathfrak m$, a contradiction. In $B/\mathfrak p$
the nonzero nonunit $\bar h$ has maximal radical. The principal
ideal theorem \citep[Tag~00KV]{Stacks} therefore makes that
local domain one-dimensional. The radical assertion follows
from the same parameter ideal.
\end{proof}

\begin{proposition}[Horizontal properness]
\label{proposition-horizontal-properness}
Let $(A,I)$ be a Noetherian henselian ring pair.
Let $Y$ be integral, separated and of finite type over $A$,
and suppose its generic point is outside $Y_I=Y\times_A A/I$.
If every closed point of $Y$ lies in $Y_I$, then $Y$ is proper
over $A$.
\end{proposition}
\begin{proof}
Nagata compactification \citep[Tag~0F41]{Stacks} embeds $Y$
as an open subscheme of a proper $A$-scheme. Replacing the
compactification by the reduced closure of $Y$, call it
$\overline Y$, makes it integral with $Y$ dense.
Suppose the boundary $D=\overline Y\setminus Y$ is nonempty.
Its proper image in $\Spec A$ is closed and nonempty, so
contains a maximal ideal $\mathfrak n$. Every maximal ideal
contains $I$. Choose a closed point $z$ of the nonempty fibre
$D_{\mathfrak n}$. It is closed in $\overline Y$ and lies in
$\overline Y_I$.

The local ring $B=\OO_{\overline Y,z}$ is a Noetherian domain.
Its boundary ideal contains a nonzero element $g$: the generic
point lies in $Y$. Some element of $I$ has nonzero image $f$
in $B$: the generic point is outside $\overline Y_I$.
Thus $h=fg$ is a nonzero element of the maximal ideal of $B$.
Apply Lemma~\ref{lemma-local-curve-avoidance}, obtaining a prime
$\mathfrak p$ avoiding $h$. Let $c$ be the corresponding point
of $\overline Y$, and let $C$ be its reduced closure.
Then $C$ is integral and proper over $A$, contains $z$, and
its generic point $c$ lies in $Y\setminus Y_I$.

The local ring of $C$ at $z$ is $B/\mathfrak p$.
Since $f\in I$ and
$\sqrt{\mathfrak p+(h)}=\mathfrak m_B$, the closed fibre
$C_I$ has dimension zero at $z$. In a Noetherian scheme a
closed point with zero-dimensional local ring is isolated:
it is a zero-dimensional irreducible component, and removing
the finitely many other components gives its open singleton.
Thus $\{z\}$ is open and closed in $C_I$.
The proper henselian connectedness theorem
\citep[Tag~0A0B]{Stacks} implies that $C_I$ is connected,
because $C$ is integral. Therefore $|C_I|=\{z\}$.

Now $C\cap Y$ is a nonempty closed subset of $Y$ and is
disjoint from $Y_I$, since $z\notin Y$.
A nonempty closed subset of a Noetherian scheme has a closed
point. Such a point is closed in $Y$ and lies outside $Y_I$,
contradicting the hypothesis. The boundary is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-noetherian-henselian-comparison}]
First allow an arbitrary Noetherian base and assume $(H_0)$.
Write $A^h$ for the henselization of $(A,I)$. We give the
factorization argument underlying Pippi's proper case
\citep[proof of Lemma~7]{Pippi2017}. An affine \'etale neighbourhood
$V\to\Spec A$ of $\Spec(A/I)$ comes with a section there. Its pullback
to $Z$ extends uniquely to a section of $V\times_A X\to X$ by $(H_0)$
applied to the represented \'etale sheaf. Uniqueness makes these sections
compatible under maps of neighbourhoods. Their limit gives
$X\to\Spec A^h$ by the construction of henselization
\citep[Tag~0A02]{Stacks}. The ring $A^h$ is Noetherian and
$A^h/IA^h=A/I$ \citep[Tags~0AGU, 0AGV]{Stacks}. The composite $A\to A^h\to\Gamma(X,\OO_X)$ is the original structure map, so $IA^h$ generates $I\OO_X$ and the new closed fibre is canonically $Z$. An affine open of $X$ of finite type over $A$ has the
same finite set of algebra generators over $A^h$. The relative diagonal
over $A^h$ is a base change of the one over $A$. Thus $X$ remains
separated and of finite type. Every closed point $x$ is in $Z$:
otherwise the open immersion $X\setminus\{x\}\to X$ has a section over
$Z$ and none over $X$. We may now work over a henselian pair and assume
only the closed-point condition.

Let $W\subset X$ be the reduced closure of $X\setminus Z$.
Its finitely many irreducible components are integral and horizontal,
and their closed points are closed in $X$. Each is proper over the
henselian base by Proposition~\ref{proposition-horizontal-properness}.
After any base change, the image of a closed subset of $W$ is the finite
union of its images from the proper components and is closed. Hence $W$
is proper. Set $T=W\times_X Z$. The scheme $X$ is covered by the
two closed subsets $W$ and $Z$.

For the inclusions $a:W\to X$, $i:Z\to X$, $c:T\to X$, consider
the canonical map of sheaves of spaces
\[
 E\longrightarrow
 a_*a^{-1}E\mathbin{\times^{h}_{c_*c^{-1}E}}i_*i^{-1}E .
\]
It is an equivalence. Indeed, inverse images preserve truncation, as
do direct images and finite limits. Thus it suffices to evaluate on
geometric stalks \citep[\S2.2, Corollary~2.14]{HHW2024}. For each
closed immersion displayed here the stalk of its direct image is the
stalk on the piece if the geometric point belongs to it, and the
terminal space otherwise, by nonabelian proper base change
\citep[Corollary~2.31]{HHW2024}. Its hypotheses apply since our
schemes are Noetherian, the closed immersions are proper and inverse
images of torsion sheaves are torsion. At a point of $T$ the displayed
map identifies a space with its pullback along two identities; at any
other point exactly one of the two pieces contributes its stalk.

Global sections preserve homotopy pullbacks. Proper henselian comparison
for $W$ identifies $\Gamma(W,E|_W)$ with $\Gamma(T,E|_T)$
\citep[Corollary~2.34]{HHW2024}. The projection of the pullback to
$\Gamma(Z,E|_Z)$ is consequently an equivalence. Taking $E$ constant
with any $\pi$-finite value identifies the functors represented by the
profinite shapes. Taking $E=K(\mathcal F,q)$ gives the abelian assertion,
by the filtered-colimit argument in
Proposition~\ref{proposition-proper-henselian-comparison}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corollary-closed-point-criterion}]
Condition $(H_0)$ implies the closed-point condition: if a
closed point $x$ lay outside $Z$, the open subterminal sheaf
represented by $X\setminus\{x\}$ would have a section over $Z$
and no section over $X$.
Theorem~A gives the torsion comparison from the closed-point
condition. Conversely, if $x$ is such a closed point, the
direct image of $\underline{\ZZ/2\ZZ}$ from $\Spec\kappa(x)$
has nonzero global sections on $X$ and zero restriction to $Z$,
contradicting even degree-zero torsion comparison.

It remains to deduce $(H_0)$ from the closed-point condition.
Use $W,T$ from the proof of Theorem~A. For sheaves of sets
the closed-immersion stalk formula \citep[Tag~04FX]{Stacks} identifies $\mathcal F$ with
\[
 a_*\mathcal F|_W
 \mathbin{\times}_{c_*\mathcal F|_T} i_*\mathcal F|_Z.
\]
Proper comparison of sections on $W$ and $T$ then identifies
its global sections with $\Gamma(Z,\mathcal F|_Z)$.
\end{proof}

\begin{corollary}[Flat local bases of positive dimension]
\label{corollary-flat-local-properness}
Let $(A,\mathfrak m)$ be a henselian Noetherian local ring
with $\dim A>0$. If $X$ is flat, separated and of finite type
over $A$, and every closed point of $X$ lies in $X_{\mathfrak m}$,
then $X$ is proper over $A$. In particular this holds under
$(H_0)$ for the closed fibre. Theorem~A also applies to every
separated finite-type scheme over a henselian discrete
valuation ring whose closed points lie in the closed fibre,
without a flatness hypothesis.
\end{corollary}
\begin{proof}
Every generic point of $X$ maps to a minimal prime of $A$,
by going down for a flat map. A minimal prime of a
positive-dimensional local ring is not its maximal ideal.
Thus $X\setminus X_{\mathfrak m}$ is dense. The proper
horizontal union $W$ in Theorem~A has the same underlying
space as $X$. Universal closedness of $W$ implies universal
closedness of $X$, because nilpotent thickenings have the same
underlying space after every base change. Hence $X$ is proper.
The discrete-valuation-ring assertion is a direct case of
Theorem~A.
\end{proof}

The hypotheses in the properness assertion have simple boundaries.
Over an Artinian local ring, the affine line has the same \'etale
sheaf theory as its closed fibre and satisfies $(H_0)$, but is
not proper. Over a positive-dimensional local ring the affine
line over the residue field gives a nonflat example with the
same feature.

\section{The two-branch construction and the double}
This section constructs the input to Theorem~B and proves its
degree-zero and degree-one assertions.

A domain will be called a Goldman domain here if its fraction field
is obtained by inverting one nonzero element. For a local domain
$R$ and $0\ne d$ in its maximal ideal, the equality
$R[1/d]=\Frac(R)$ says that $D(d)$ is just the generic point.
This elementary feature is what the double construction needs.

\begin{lemma}[An input from Nagata's corrected example]
\label{lemma-nagata-fractions}
There exist a normal local domain $(R,\mathfrak m)$,
a nonzero $d\in\mathfrak m$, and $a,b\in\Frac(R)$ such that
\[
 R[1/d]=\Frac(R),\qquad ab=d,\qquad
 a,b\notin R.
\]
\end{lemma}
\begin{proof}
We specify the published ring and then check the additional fractions.
Let $K$ be an algebraic closure of $\mathbf Q(t)$ with an extension
$w$ of the $t$-adic valuation, normalized by $w(t)=1$.
Its value group is $\mathbf Q$. Indeed an algebraic equation forces
two terms of least value and hence rational value for an algebraic
element, while roots of $t$ give every rational value.
Let $x$ be transcendental over $K$ and set $\alpha=\sqrt2$.
For $\alpha\leq\lambda\leq2\alpha$ use the Gauss valuation
\[
 v_\lambda\left(\sum_j c_jx^j\right)
       =\min_j\{w(c_j)+j\lambda\},
\]
and, for every $e\in K$ with $\alpha<w(e)<2\alpha$, use
\[
 v_e\left(\sum_j c_j(x+e)^j\right)
       =\min_j\{w(c_j)+2j\alpha\}.
\]
Extend by quotients and let $N$ be the intersection of these
valuation rings in $K(x)$.
\citet[Theorem~1, pp.~29--31]{Nagata1952}, with the corrected
proof \citep[pp.~209--212]{Nagata1955}, proves that $N$ is
completely integrally closed and has exactly one nonzero prime.
This is the precise known theorem used for normality, locality
and dimension one.

Choose a fourth root $d$ of $t$ in $K$ and set
\[
 a=d^8/x=t^2/x,\qquad b=d^{-7}x.
\]
All defining valuations take the value $1/4$ on $d$, so it
is a nonzero nonunit, and $ab=d$. The endpoint values are
\[
 \begin{array}{c|cc}
       &v_\alpha&v_{2\alpha}\\ \hline
 a&2-\sqrt2>0&2-2\sqrt2<0\\
 b&\sqrt2-7/4<0&2\sqrt2-7/4>0 .
 \end{array}
\]
Each of $a,b$ has a negative value at an endpoint and lies outside $N$.
Also $x\in N$, and for every $c\in K$ some $d^qc$ belongs to
$N$. Thus $\Frac(N)=K(x)$. Since the only primes of $N$
are zero and its maximal ideal, $N[1/d]=K(x)$.

We can therefore take $R=N$.
\end{proof}

\begin{lemma}[Two branches in a normal local overring]
\label{lemma-normal-overring-two-branches}
Let $(R,\mathfrak m)$ be a normal local domain,
$0\ne d\in\mathfrak m$, and $a,b\in K=\Frac(R)$ with
$ab=d$ and $a,b\notin R$. There is a normal local domain
$(B,\mathfrak n)$ with
$R[a,b]\subseteq B\subseteq K$ and primes
$\mathfrak p,\mathfrak q\subsetneq\mathfrak n$ such that
\[
 b\in\mathfrak p,\quad a\notin\mathfrak p,\qquad
 a\in\mathfrak q,\quad b\notin\mathfrak q,\qquad
 a,b\in\mathfrak n.
\]
If $R[1/d]=K$, then $B[1/d]=K$. Henselianity of $R$ is
not required for this lemma.
\end{lemma}
\begin{proof}
Consider the projective conic
\[
 Q=\operatorname{Proj}R[A,B',C]/(AB'-dC^2).
\]
Let $Y$ be the reduced closure of the $K$-point $[a:b:1]$.
It is integral and proper over $R$, its generic fibre is
$\Spec K$, and its chart $C\ne0$ is $\Spec R[a,b]$.
The normal-base connectedness theorem
\citep[Tag~0AY8]{Stacks} gives
\[
 \Gamma(Y,\OO_Y)=R,\qquad
 Y_0=Y\times_R R/\mathfrak m\ \hbox{connected}.
\]
All its hypotheses hold: the base is normal and integral,
$Y$ is reduced, its only generic point dominates the base,
and the generic global-function ring is $K$.

Write $k=R/\mathfrak m$. The special conic $Q_0$ is the
union of the lines $A=0$ and $B'=0$, meeting at
$o=[0:0:1]$. Their infinity points are
$P_a=[1:0:0]$ and $P_b=[0:1:0]$.
If $P_a\notin Y_0$, then $Y$ avoids the section $V(B',C)$:
its intersection with this section is a closed subset of the
local spectrum $\Spec R$ missing the closed point, hence empty.
The rational function $a$ is regular on that complement,
being $A/C$ on $D_+(C)$ and $dC/B'$ on $D_+(B')$.
It would belong to $\Gamma(Y,\OO_Y)=R$, a contradiction.
Similarly $P_b\in Y_0$.

A connected closed subset of two projective lines containing
these two infinity points must contain both lines.
If its intersection with the line $B'=0$ were proper, that
intersection would be finite; removing the other line and
the other finitely many points would isolate $P_a$ as a
nonempty proper clopen subset. This contradicts connectedness.
The other line is treated in the same way. Thus $Y_0$ has
the whole support of $Q_0$.

Normalize $Y$ in $K$. The morphism
$Y^\nu\to Y$ is integral, surjective and birational
\citep[Tag~035Q]{Stacks}; it need not be finite.
By \citet[Tag~0817(1)]{Stacks}, its integral quasi-coherent
algebra is the directed union of finite quasi-coherent
subalgebras. Hence
\[
 Y^\nu=\varprojlim_\gamma Y_\gamma
\]
with $Y_\gamma$ integral, finite over $Y$ and birational
over $R$. Each $Y_\gamma$ is proper, and the same
normal-base connectedness theorem makes its special fibre
connected. The limit $T=(Y^\nu)_0$ is nonempty and connected.
For the latter assertion use the section-limit theorem
\citep[Tag~01Z0]{Stacks}:
$\Gamma(T,\OO_T)=\varinjlim_\gamma
\Gamma((Y_\gamma)_0,\OO)$.
An idempotent descends to a finite stage and satisfies its
equation at a later stage, where it is zero or one.
There is therefore no nontrivial clopen subset of $T$.

The morphism $T\to Q_0$ is integral and surjective.
Let $U_a$ and $U_b$ be the inverse images of
$D_+(C)\cap D_+(A)$ and $D_+(C)\cap D_+(B')$.
These are disjoint nonempty quasi-compact opens.
Their complement $F$ lies over the three points
$P_a,P_b,o$ and is a closed profinite subspace:
each of its three fibres is the spectrum of an algebra
integral over a field, hence is zero-dimensional and
profinite by \citet[Tag~04MG]{Stacks}.

We claim $T=\overline{U_a}\cup\overline{U_b}$.
Otherwise their complementary open $O$ is a nonempty subset
of $F$. Choose a nonempty clopen subset $V$ of the profinite
space $F$ contained in $O$. It is closed in $T$.
Writing $V=F\cap W$ for an open $W\subset T$ gives
$V=O\cap W$, so it is open in $T$ as well.
It is proper since $U_a$ is nonempty, contradicting connectedness.
The two closures therefore intersect, and their intersection
lies over the intersection point $o$ of the two lines.

Choose $z$ in that intersection. On the affine chart $C\ne0$,
write $T'$ for the integral closure of $R[a,b]$ in $K$ and
$\mathfrak N$ for the prime corresponding to $z$. Put
$B=T'_{\mathfrak N}$, with maximal ideal $\mathfrak n$.
It is a normal local domain, and $a,b\in\mathfrak n$.
The point $z$ lies in the closure of $D(a)$ in
$\Spec(T'/\mathfrak mT')$. Thus the image of $a$ is not
nilpotent in $B/\mathfrak mB$: otherwise an equation
$sa^r\in\mathfrak mT'$ with $s\notin\mathfrak N$ would
give an open neighborhood of $z$ missing that $D(a)$.
Choose a prime of $B/\mathfrak mB$ avoiding $a$.
Its inverse image $\mathfrak p$ contains $b$, because
$ab=d\in\mathfrak mB$, and is strictly below $\mathfrak n$.
The identical argument supplies $\mathfrak q$ avoiding $b$
and containing $a$. Finally $R\subseteq B\subseteq K$
implies $B[1/d]=K$ whenever $R[1/d]=K$.
\end{proof}

\begin{proposition}[The double of a strictly local Goldman domain]
\label{proposition-goldman-double}
Let $(A,\mathfrak m)$ be a strictly henselian local domain.
Suppose $0\ne d\in\mathfrak m$, $A[1/d]=\Frac(A)$, and
$T_0=D(h)\cap V(d)$ is nonempty and disconnected for some
$h\in A$. Glue two copies of $S=\Spec A$ by the identity on
$U=D(h)$ to form $X$, and put $Z=V_X(d)$.
Then $X$ is integral, quasi-compact and quasi-separated,
$Z$ is a principal effective Cartier divisor, and $(X,Z)$
satisfies $(H_0)$. For every abelian group $\Lambda$,
\[
 H^1(X,\underline\Lambda)=0,\qquad
 H^1(Z,\underline\Lambda)
   =\Gamma(T_0,\underline\Lambda)/\Lambda.
\]
If $A$ is normal, so is $X$. Any nontrivial clopen partition
of $T_0$ gives a direct summand $\Lambda$ in the second group.
\end{proposition}
\begin{proof}
The two affine charts meet in a nonempty affine open, so $X$
is integral and quasi-compact quasi-separated. Normality is
local. The functions $d$ agree on the overlap, and they are
nonzerodivisors on both domain charts; hence $Z$ has the
asserted Cartier property. The two closed charts
$Z_i=\Spec(A/dA)$ are strictly local.

For any sheaf of sets $\mathcal F$ on $X_{\et}$, sections on
$S_i$ and on $Z_i$ are both its stalk at the same closed
geometric point \citep[Tag~03QO]{Stacks}.
A section on $Z$ therefore lifts uniquely to sections
$s_1,s_2$ on $S_1,S_2$, which agree on $T_0$.
On $U$, the locus where their geometric germs agree is
open: an equality of germs is witnessed on an \'etale
neighborhood; its image is open, and equality descends
along that neighborhood's surjective \'etale cover of
the image. Call this open locus $E$.
It contains $T_0$. The complement of $T_0$ in $U$ is
only the generic point $\eta$, because $A[1/d]$ is a field.
Since $T_0$ is nonempty, $E$ is a nonempty open of the
integral scheme $U$ and contains $\eta$. Thus $E=U$.
The lifted sections agree and glue. Their uniqueness on
each chart proves injectivity as well, establishing $(H_0)$.

The same strict-local theorem gives zero higher cohomology
on each $S_i$ and $Z_i$ for every abelian sheaf.
The schemes $S_i$ and $U$ are connected, so their sections
of the constant sheaf $\underline\Lambda$ are $\Lambda$.
Mayer--Vietoris \citep[Tag~0A50]{Stacks} consequently gives
\[
 H^1(X,\underline\Lambda)
  =\operatorname{coker}\bigl(\Lambda^2
       \xrightarrow{(r,s)\mapsto r-s}\Lambda\bigr)=0
\]
and the stated formula for $H^1(Z,\underline\Lambda)$.
If $T_0=T_1\amalg T_2$ is a partition into two nonempty
clopen subsets, sending $\lambda$ to the function
$\lambda$ on $T_1$ and $0$ on $T_2$ gives an injection
into the quotient by constants. Choose a point in each
part. Difference of the two evaluations is a retraction,
so the injection splits.
\end{proof}

\begin{proposition}[A double with a Jacobson-radical overlap]
\label{proposition-jacobson-overlap-double}
Let $(A,\mathfrak m)$ be a strictly henselian local ring,
let $I\subseteq\mathfrak m$, and let $h\in A$.
Suppose $U=\Spec A_h$ is nonempty and connected,
$IA_h\subseteq\operatorname{Jac}(A_h)$, and
$T=\Spec(A_h/IA_h)$ is disconnected.
Let $X$ be the double of $\Spec A$ along $U$, and let
$Z\subset X$ be obtained by doubling $\Spec(A/I)$ along $T$.
Then $X$ is quasi-compact quasi-separated, $(X,Z)$ satisfies
$(H_0)$, and for every abelian group $\Lambda$,
\[
 H^1(X,\underline\Lambda)=0,\qquad
 H^1(Z,\underline\Lambda)=\Gamma(T,\underline\Lambda)/\Lambda.
\]
A nontrivial clopen partition of $T$ splits off a copy of
$\Lambda$ in the second group. No domain hypothesis on $A$
is required.
\end{proposition}
\begin{proof}
Every ideal contained in the maximal ideal of a henselian
local ring is a henselian ideal \citep[Tag~0DYD]{Stacks}.
Thus the chart pairs
$(A,I)$ are henselian. For a finite map $Y\to X$, any
clopen subset of $Y\times_X Z$ extends uniquely to a
clopen subset over each of the two affine charts, by the
idempotent criterion for henselian pairs
\citep[Tag~09XI]{Stacks}.

Write $Y\times_X U=\Spec B$, with $B$ finite over $A_h$.
Every maximal ideal of $B$ contracts to a maximal ideal
of $A_h$, so $IB\subseteq\operatorname{Jac}(B)$.
The symmetric difference of the two chartwise extensions
is clopen in $\Spec B$ and misses $V(IB)$. If it were
nonempty, its affine clopen component would have a maximal
point, which is also a maximal point of $\Spec B$ and
therefore belongs to $V(IB)$. This contradiction proves
that the extensions agree. They glue uniquely to a clopen
subset of $Y$.
The finite-clopen criterion of
Proposition~\ref{proposition-known-henselian-criteria}
gives $(H_0)$; its quasi-compactness and quasi-separatedness
hypotheses hold because the two affine charts have the
affine intersection $U$.

Both chart rings $A$ and $A/I$ are strictly henselian
local. Their higher abelian \'etale cohomology vanishes,
and $U$ is connected. The two Mayer--Vietoris sequences
are therefore the same difference sequences used in
Proposition~\ref{proposition-goldman-double}, and give
the two displayed groups. The evaluation difference on
two clopen parts gives the stated splitting, as there.
\end{proof}

\begin{proof}[Proof of Theorem~B]
Take $R,d,a,b$ from Lemma~\ref{lemma-nagata-fractions}
and apply Lemma~\ref{lemma-normal-overring-two-branches}.
Put $h=a+b$ in the resulting normal local domain $B$.
Both branch primes avoid $h$, while $h$ is in the maximal
ideal. In $B_h/dB_h$, the element
\[
 e=\frac{a}{a+b}
 \quad\hbox{satisfies}\quad
 e^2-e=-\frac{ab}{(a+b)^2}=0.
\]
It has value $1$ at the prime containing $b$ and value $0$
at the prime containing $a$. Thus $D(h)\cap V(d)$ has two
nonempty clopen pieces.

Set $A=B^{\mathrm{sh}}$. It remains a normal local domain
\citep[Tag~06DI]{Stacks}. The ring $A[1/d]$ is ind-\'etale over the field $B[1/d]$
and is a domain. Each element comes from an \'etale algebra of finite
presentation over that field, hence from a product of finite separable
field extensions. Its image in a domain factors through one field.
Every nonzero element of $A[1/d]$ is thus invertible, proving
$A[1/d]=\Frac(A)$. Faithful flatness preserves nonemptiness
of each of the two clopen pieces after base change.
Proposition~\ref{proposition-goldman-double} now constructs
the normal integral scheme $X$ and its divisor $Z$, proves
$(H_0)$, and gives the asserted groups and direct summands.

For completeness, the construction is outside the
separated and Noetherian classes for explicit reasons.
The two maps $S\to X$ agree on the dense proper open
$U$, but differ at the closed point. If $X$ were separated,
their equalizer would be closed, forcing equality on all
of $S$. Hence $X$ is nonseparated.

Proposition~\ref{proposition-henselian-double-finite-covers} below
also computes $\pi_1^{\et}(X)$ and supplies the asserted split
surjection for $Z$, using the two clopen pieces just constructed.

The ring $A$ is not Noetherian. Its two lifted branch
primes give a nonzero prime strictly below its maximal
ideal. If $A$ were Noetherian, every nonzero prime would
contain $d$, and the finitely many minimal primes
$P_1,\ldots,P_r$ over $(d)$ would all have height one
by the principal ideal theorem. None would be maximal.
Prime avoidance gives an element $x$ of the maximal
ideal outside their union. A prime minimal over $(x)$
is nonzero of height one, contains $d$, and therefore
contains some $P_i$. The heights force equality,
contradicting the choice of $x$.
\end{proof}

\begin{proposition}[Finite covers of the double]
\label{proposition-henselian-double-finite-covers}
In the situation of Proposition~\ref{proposition-jacobson-overlap-double}
or Proposition~\ref{proposition-goldman-double}, choose a geometric point
of the nonempty closed overlap $T$ as base point for $X$ and $Z$.
Then $\pi_1^{\et}(X)=1$. For a finite partition $P$ of $T$ into
nonempty clopen sets, mark the unique part containing the base point.
Let $F_P$ be the free profinite group on the unmarked parts. Then
\[
 \pi_1^{\et}(Z)\simeq \varprojlim_{P} F_P .
\]
Refinement sends a generator to the generator of its containing part,
or to the identity when that part is marked. Every projection is a
split epimorphism.
\end{proposition}

\begin{proof}
Each chart of $Z$ is strictly local, so each finite \'etale cover on
it is a disjoint union of copies of the chart
\citep[Tags~04GK, 03QO]{Stacks}. Gluing two such covers amounts to
giving two finite sets $L_1,L_2$ and a locally constant bijection
$g:T\to\operatorname{Bij}(L_1,L_2)$: a map between trivial finite
covers over $T$ is precisely a locally constant map to the finite set
of maps between the fibres. The usual gluing of schemes on an open
cover is effective; finiteness and \'etaleness are local on the target.
Evaluation at the chosen point identifies $L_2$ with $L_1=:L$.
The datum becomes a locally constant function $T\to\operatorname{Sym}(L)$
whose value at the point is the identity. Morphisms are the maps of
finite sets intertwining these permutations pointwise.

Every such function factors through its finite clopen partition by
values. For a fixed partition $P$ the resulting category, with
underlying finite set as fibre functor, is the category of finite
continuous $F_P$-sets. Two actions and any comparison between them
can be evaluated at a common refinement. The transition maps
$F_Q\to F_P$ for $Q$ refining $P$ are surjective: every unmarked
part of $P$ has at least one subpart in $Q$. All projections from
the inverse limit are therefore surjective by compactness. A finite
continuous action of the limit factors through a stage, because its
open kernel contains the kernel of a projection to a common stage.
This identifies the category and fibre functor of all finite covers
with those of the displayed limit, and hence identifies the groups
\citep[Theorem~58.6.2]{Stacks}. Choosing lifts in the limit of the
finitely many generators of $F_P$ provides a continuous section by
freeness. For $X$ the same argument applies to the connected overlap
$U$: its only clopen partition has one part, giving the trivial group.
\end{proof}

For two clopen parts a cover of degree two is particularly simple:
glue two labelled sheets by the identity over one part and by the
transposition over the other. It is connected, since both labels lie
in the same orbit. The computation for $X$ shows directly why this
cover of $Z$ cannot extend. More generally a partition into two
parts gives $F_P=\widehat{\ZZ}$.

The one-element fraction-field condition is classical
\citep[Lemma~3 and Theorem~1]{Gilmer1966PseudoRadical}.
Constant-residue pullbacks occur in
\citet[Example~3.10]{Olberding2017ValuationTopology}; his
Example~4.6 gives a nonlocal two-dimensional Pr\"ufer Goldman
domain with a unique nonzero nonmaximal prime.
The correspondence between closed connected valuation sets and
normal local overrings of a two-dimensional regular local ring,
apart from the essential and divisorial valuation rings, in
\citet[Theorem~1.2]{HeinzerLoperOlberdingToeniskoetter2024}
suggested considering all positive monomial weights together.
The argument below proves locality and the complete four-point
spectrum directly.

\begin{proposition}[A normal local Goldman domain with two branches]
\label{proposition-explicit-normal-goldman-domain}
Let $k$ be any field and put $K=k(x,y)$, where $x,y$ are
algebraically independent. For relatively prime positive integers
$a,b$, let $v_{a,b}$ be the monomial valuation with
$v_{a,b}(x)=a$ and $v_{a,b}(y)=b$, and let
$\mathfrak m_{a,b}$ be the maximal ideal of its valuation ring.
Then
\[
 B=\bigcap_{\substack{a,b>0\\(a,b)=1}}
       (k+\mathfrak m_{a,b})\subset K
\]
is a normal local domain with residue field $k$ and fraction
field $K$. It satisfies $B[1/(xy)]=K$, and its entire spectrum is
\[
 \Spec B=\{(0),P_x,P_y,\mathfrak m\},\qquad
 P_x,P_y\subsetneq\mathfrak m,
\]
where $P_x,P_y$ are incomparable. In particular $\dim B=2$.
More precisely,
\begin{align*}
 P_x&=\sqrt{xB}=B\cap xk(y)[x]_{(x)},&
 B/P_x&=k[y]_{(y)},& B_{P_x}&=k(y)[x]_{(x)},\\
 P_y&=\sqrt{yB}=B\cap yk(x)[y]_{(y)},&
 B/P_y&=k[x]_{(x)},& B_{P_y}&=k(x)[y]_{(y)}.
\end{align*}
The domain is not completely integrally closed.
\end{proposition}
\begin{proof}
We first identify the valuation rings and prove normality. On
polynomials, $v_{a,b}$ is the minimum of the weights $ai+bj$ of
the nonzero monomials $x^iy^j$. Initial forms multiply without
vanishing, so this minimum is additive on products and extends
to a valuation on $K$. Choose integers $u,v$ with $au+bv=1$.
The Laurent monomials $\pi=x^uy^v$ and $t=x^by^{-a}$ have
exponent matrix of determinant $-1$, whence
$K=k(\pi,t)$. The valuation is the $\pi$-adic valuation on
$k(t)(\pi)$. Its valuation ring is therefore
$k(t)[\pi]_{(\pi)}$, with residue field $k(t)$.

The field $k$ is relatively algebraically closed in $k(t)$.
Indeed, if a nonconstant rational function $r=p(t)/q(t)$ were
algebraic over $k$, the nonzero equation
$p(T)-rq(T)=0$ would make $t$ algebraic over $k(r)$ and then
over $k$. If an element of $K$ is integral over
$k+\mathfrak m_{a,b}$, its integral equation first places it in
the valuation ring, and reduction makes its residue algebraic
over $k$. That residue is thus in $k$. Consequently each
$k+\mathfrak m_{a,b}$ is integrally closed in $K$, and so is
their intersection. Also $k[x,y]_{(x,y)}\subset B$, since every
denominator with nonzero constant term has constant nonzero
residue at all the positive weights. Thus $\Frac(B)=K$.

To prove locality, for every real $r>0$ define
\[
 \nu_r\Bigl(\sum c_{ij}x^iy^j\Bigr)
       =\min_{c_{ij}\ne0}(i+rj),
 \qquad \nu_r(F/G)=\nu_r(F)-\nu_r(G).
\]
The same initial-form argument makes this well-defined. For a
fixed nonzero rational function $f$, the function
$w_f(r)=\nu_r(f)$ is continuous and piecewise affine with
finitely many pieces and rational breakpoints. At $r=b/a$,
$v_{a,b}(f)=a\nu_r(f)$. Hence $f\in B\setminus\{0\}$ implies
$w_f(r)\ge0$ for every positive real $r$, by density of the
rational slopes.

For such $f$, its zero set is also open. Write $f=F/G$ with
nonzero polynomials. If $r_0=b/a$ is a rational zero, the
constant residue condition gives some $c\in k^\times$ with
\[
 v_{a,b}(F-cG)>v_{a,b}(G)=v_{a,b}(F).
\]
Thus the full initial polynomials of $F$ and $cG$ at this
weight agree. The finitely many terms outside their common
minimum support remain heavier on a neighborhood of $r_0$.
The minimum weights of $F$ and $G$ therefore remain equal
there. If $r_0$ is irrational, each polynomial has a unique
minimum monomial. Equality of their weights forces those
monomials to have the same exponent pair, since
$i-i'+r_0(j-j')=0$. They remain the unique minima on a
neighborhood. This proves openness in both cases. The zero
set is closed by continuity, so connectedness of $(0,\infty)$
shows that either $w_f$ vanishes everywhere or it is positive
everywhere.

In the first case $f^{-1}$ also has constant nonzero residue
at every weight, and belongs to $B$. In the second case $f$
is in every $\mathfrak m_{a,b}$ and cannot be a unit. These
second-case elements, together with zero, form an ideal by
the valuation inequalities. They are exactly the nonunits,
so this ideal is the unique maximal ideal $\mathfrak m$.
For $f\in B$, choose its constant residue $c$ at weight
$(1,1)$. Either $f=c$, or $f-c$ is positive at that weight
and hence at every weight. Thus $B/\mathfrak m=k$.

Next take $f=F/G\in K^\times$, and let $D$ be the total
degree of $G$. For all positive $a,b$,
\[
 v_{a,b}(G)\le D(a+b),\qquad v_{a,b}(F)\ge0.
\]
It follows that $(xy)^{D+1}f$ has positive value at every
weight and hence lies in $B$. This proves $B[1/(xy)]=K$.
Both $x$ and $y$ lie in $\mathfrak m$, so $xy$ is a nonzero
nonunit. Every nonzero prime of $B$ contains $xy$: otherwise
its extension would be a nonzero proper prime of this field.

Let $v_x,v_y$ be the usual coordinate valuations on $K$.
The finite minimum formulas give
\[
 \lim_{r\downarrow0}\nu_r(f)=v_x(f),\qquad
 \lim_{r\to\infty}\frac{\nu_r(f)}r=v_y(f).
\]
Consequently $B$ lies in both endpoint valuation rings
$V_x=k(y)[x]_{(x)}$ and $V_y=k(x)[y]_{(y)}$. Define
$P_x=B\cap xV_x$ and $P_y=B\cap yV_y$. These are prime,
and $x\in P_x\setminus P_y$, $y\in P_y\setminus P_x$.
They lie strictly below $\mathfrak m$.

We show $P_x=\sqrt{xB}$. Only the inclusion from left to
right needs proof. For $0\ne f\in P_x$, the function $w_f$
is positive everywhere and has positive limit $v_x(f)$ at
zero. On a sufficiently long tail it is affine with
nonnegative slope $v_y(f)$, so it has a positive lower bound
there as well. On the intervening compact interval it has a
positive minimum. Thus $\epsilon=\inf_{r>0}w_f(r)>0$.
Choose $n$ with $n\epsilon>1$. Then
$\nu_r(f^n/x)=nw_f(r)-1>0$ at every slope, so $f^n/x\in B$.
This proves the asserted radical equality, and symmetry gives
$P_y=\sqrt{yB}$. Every nonzero prime consequently contains
$P_x$ or $P_y$. A nonzero prime below $P_x$ cannot contain
$y$, so it equals $P_x$; similarly $P_y$ has height one.

The residue homomorphism $\rho_x:V_x\to k(y)$ has kernel
$P_x$ on $B$. Its image contains $k[y]_{(y)}$. For the
reverse inclusion take $f\in B\setminus P_x$. After removing
the same lowest power of $x$ from its numerator and
denominator, write
\[
 f=\frac{F_0(y)+xF_1(x,y)}{G_0(y)+xG_1(x,y)},
 \qquad F_0,G_0\ne0.
\]
For every sufficiently small positive $r$, the lowest
$x$-exponents determine the minimum weights, giving
\[
 \nu_r(f)=r\bigl(\operatorname{ord}_y F_0-
                       \operatorname{ord}_y G_0\bigr)
           =r\operatorname{ord}_y\rho_x(f)\ge0.
\]
Thus $\rho_x(f)\in k[y]_{(y)}$, proving the quotient formula.
The formula for $B/P_y$ follows by symmetry. Each quotient
has exactly two primes. Since every nonzero prime of $B$
contains $P_x$ or $P_y$, these formulas prove the complete
four-point spectrum and $\dim B=2$.

The localization calculation also gives $B[1/y]=V_x$.
Indeed, write $0\ne f\in V_x$ as $x^rP_0/Q_0$ with $r\ge0$
and $P_0,Q_0\in k[x,y]$ both indivisible by $x$.
Put $j=\operatorname{ord}_y Q_0(0,y)$. The denominator has
a monomial of weight $bj$, so
\[
 v_{a,b}(y^{j+1}f)\ge ra+b>0
\]
for every positive weight. Thus $y^{j+1}f\in B$, proving
$V_x\subseteq B[1/y]$. The reverse inclusion follows since
$B\subseteq V_x$ and $y$ is a unit there. Since $y\notin P_x$,
we obtain $V_x=B[1/y]\subseteq B_{P_x}\subseteq V_x$.
Symmetry gives $B[1/x]=B_{P_y}=V_y$.

Finally, let $h=x/(x+y)$. At weight $(1,1)$ its residue is
nonconstant, so $h\notin B$. But $\nu_r(h)=1-\min(1,r)\ge0$.
Hence $xyh^n$ has positive value at every slope for each
$n\ge0$, and lies in $B$. This is almost integrality with
one fixed nonzero multiplier, proving failure of complete
integral closedness.
\end{proof}

Both features of the intersection are necessary for this
locality argument. Omitting the constant-residue condition
admits $x/(x+y)$ and $y/(x+y)$ as nonunits whose sum is one.
Omitting even one positive rational slope also destroys locality.
If the primitive pair $(p,q)$ is omitted, take
$H=x^q/(x^q+y^p)$. At every remaining weight the two monomials
have different weights, so $H$ and $1-H$ have residues zero
or one and belong to the intersection. There are remaining weights with $aq>bp$ and with $aq<bp$,
making each a nonunit at some weight, although their sum is one. The missing slope is
precisely where $H$ has nonconstant residue. Coprimality itself
only normalizes the valuations: allowing all positive integral
pairs gives the same intersection.

\begin{corollary}[A dimension-two sufficient input]
\label{corollary-dimension-two-goldman-input}
Suppose $(B,\mathfrak m)$ is a normal local domain of dimension
two, and $0\ne d\in\mathfrak m$ satisfies
$B[1/d]=\Frac(B)$. If $B$ has two distinct height-one primes,
its strict henselization supplies the input of
Proposition~\ref{proposition-goldman-double} and hence a
counterexample as in Theorem~B.
\end{corollary}
\begin{proof}
Let $\mathfrak p$ and $\mathfrak q$ be the two primes.
Every nonzero prime of $B$ contains $d$, since $B[1/d]$ is
a field. Prime avoidance gives
$h\in\mathfrak m\setminus(\mathfrak p\cup\mathfrak q)$.
Every prime of $B_h/dB_h$ comes from a nonzero nonmaximal
prime of $B$. Such primes have height one: a chain of length
two ending at one of them could be extended by $\mathfrak m$,
contradicting $\dim B=2$. They cannot contain one another.
Thus $\Spec(B_h/dB_h)$ is zero-dimensional and has at least
the two points induced by $\mathfrak p$ and $\mathfrak q$.
A zero-dimensional affine spectrum is a profinite space
\citep[Tag~04MG]{Stacks}; distinct points can be separated
by a clopen subset. The displayed spectrum is therefore
disconnected.

Set $A=B^{\mathrm{sh}}$. Normality, the identity
$A[1/d]=\Frac(A)$, and nonemptiness of both clopen pieces
follow exactly as in the proof of Theorem~B, respectively
from normality under strict henselization, the ind-\'etale
field argument, and faithful flatness. Apply
Proposition~\ref{proposition-goldman-double} to $A,d,h$.
\end{proof}

Proposition~\ref{proposition-explicit-normal-goldman-domain} meets
this criterion with $d=xy$ and $h=x+y$: its two height-one
primes avoid $h$. It therefore gives a second construction
of the counterexample in Theorem~B, in addition to the
construction from Nagata's example.

\section{The obstruction after degree zero}

The localization sequence identifies precisely which cohomology
groups degree-zero comparison leaves uncontrolled.
Write $j:U=X\setminus Z\hookrightarrow X$ for the open complement.
For abelian sheaves on $U$, $j_!$ denotes extension by zero to $X$.

\begin{proposition}[Cohomology supported away from the closed pair]
\label{proposition-supported-cohomology-obstruction}
Let $i:Z\hookrightarrow X$ be a closed immersion satisfying
$(H_0)$. No quasi-compactness hypothesis is needed for the
following assertions.
\begin{enumerate}
\item Restriction on finite \'etale covers is fully faithful.
For every \'etale sheaf of groups $\mathcal G$ on $X$,
the map of pointed sets
$H^1(X,\mathcal G)\to H^1(Z,i^{-1}\mathcal G)$ is injective.
\item For every abelian sheaf $\mathcal G$ on $U$,
$H^0(X,j_!\mathcal G)=H^1(X,j_!\mathcal G)=0$.
\item All-degree torsion comparison holds for $(X,Z)$ if and
only if
\[
 H^q(X,j_!\mathcal G)=0\qquad(q\geq2)
\]
for every torsion abelian sheaf $\mathcal G$ on $U$.
In particular, it holds if the torsion \'etale cohomological
dimension of $X$ is at most one.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (1) is the degree-zero consequence in
SGA~4, Expos\'e~XII, Proposition~6.5(i); Remark~6.7(3)
explicitly removes quasi-compactness and quasi-separatedness
for this implication \citep{SGA4}.
For clarity, the mechanism is the sheaf of isomorphisms
between two torsors: its formation commutes with inverse
image, and $(H_0)$ lifts its sections uniquely. The same
argument with the sheaf of morphisms between finite \'etale
covers proves full faithfulness.

The inverse image $i^{-1}j_!\mathcal G$ is zero.
Condition $(H_0)$ therefore gives the asserted $H^0$
vanishing, and (1) gives the $H^1$ vanishing. For any
abelian $\mathcal F$ on $X$ there is an exact sequence
\citep[Tag~095L]{Stacks}
\[
 0\longrightarrow j_!j^{-1}\mathcal F
 \longrightarrow\mathcal F
 \longrightarrow i_*i^{-1}\mathcal F\longrightarrow0.
\]
Closed pushforward is exact, and its cohomology is that
of $Z$ \citep[Tags~03QP and~04CA]{Stacks}.
The long exact sequence and (2) prove that the vanishing
in (3) implies every comparison isomorphism. Conversely,
apply the assumed comparison to $\mathcal F=j_!\mathcal G$.
Extension by zero preserves torsion, so both directions
stay inside the indicated coefficient category. The final
assertion follows from the definition of cohomological
dimension.
\end{proof}

For the pair in Theorem~B and $\Lambda=\ZZ/n\ZZ$, the
same localization sequence gives an injection
$H^1(Z,\underline\Lambda)\hookrightarrow
H^2(X,j_!\underline\Lambda)$, since
$H^1(X,\underline\Lambda)=0$.
Thus the double explicitly has a nonzero supported
degree-two obstruction.

\begin{proposition}[Finite cyclic torsors test the first obstruction]
\label{proposition-cyclic-torsor-test}
Let $i:Z\hookrightarrow X$ be a closed immersion satisfying
$(H_0)$, with $X$ quasi-compact and quasi-separated, and let
$j:U=X\setminus Z\hookrightarrow X$.
The following conditions are equivalent.
\begin{enumerate}
\item $H^2(X,j_!\mathcal G)=0$ for every torsion abelian
sheaf $\mathcal G$ on $U$.
\item Restriction on $H^1$ is surjective for every torsion
abelian \'etale sheaf on $X$.
\item For every finite morphism $f:Y\to X$, every prime
$\ell$ and every $\nu\geq1$, each torsor under the constant
group $\ZZ/\ell^\nu\ZZ$ on $Y\times_X Z$ is the restriction
of such a torsor on $Y$.
\end{enumerate}
In (3) it suffices to test finite morphisms of finite
presentation. Under these conditions, restriction on $H^2$
is injective for every torsion abelian sheaf on $X$.
\end{proposition}
\begin{proof}
The equivalence of (2) and (3), together with the final
injectivity assertion, is SGA~4, Expos\'e~XII,
Proposition~6.5(iii), with $n=1$ and all primes allowed
\citep{SGA4}. Condition $(H_0)$ supplies its degree-zero
hypothesis. We give the deduction involving supported
cohomology and the finite-presentation refinement.

Condition (1) implies (2) by the localization sequence
in Proposition~\ref{proposition-supported-cohomology-obstruction}.
For the converse, we first construct an acyclic torsion
sheaf containing any given torsion sheaf $\mathcal K$ on $X$.
Embed $\mathcal K$ in an injective abelian sheaf $\mathcal I$.
For every object $V$ of the small \'etale site and every
$m\geq1$, multiplication by $m$ is surjective on
$\mathcal I(V)$: apply injectivity to multiplication by $m$
on the free abelian sheaf generated by $V$, which is a
monomorphism, as is seen on geometric stalks. Thus
\[
 0\longrightarrow\mathcal I[m]\longrightarrow\mathcal I
 \xrightarrow{m}\mathcal I\longrightarrow0
\]
is exact and remains surjective on global sections.
Its long exact sequence shows that $\mathcal I[m]$ is
acyclic for global sections. The torsion sheaf
$\mathcal T=\varinjlim_r\mathcal I[r!]$ contains
$\mathcal K$ and is acyclic, because cohomology on $X$
commutes with filtered colimits \citep[Tag~03Q5]{Stacks}.

Take $\mathcal K=j_!\mathcal G$ and put
$\mathcal Q=\mathcal T/\mathcal K$. Both $\mathcal T$
and $\mathcal Q$ are torsion. Since $i^{-1}\mathcal K=0$,
restriction identifies $i^{-1}\mathcal T$ with
$i^{-1}\mathcal Q$. By (2) and $H^1(X,\mathcal T)=0$,
we have $H^1(Z,i^{-1}\mathcal T)=0$.
Proposition~\ref{proposition-supported-cohomology-obstruction}(1)
then gives $H^1(X,\mathcal Q)=0$. The long exact sequence
of $0\to\mathcal K\to\mathcal T\to\mathcal Q\to0$
gives $H^2(X,\mathcal K)=0$, proving (1).

For the refinement, suppose the cyclic test is known for
finite morphisms of finite presentation. Every constructible
abelian sheaf $\mathcal F$ embeds in a finite direct sum
\[
 \mathcal F\hookrightarrow
 \bigoplus_{a=1}^r(f_a)_*\underline{M_a},
\]
where $f_a$ is finite and finitely presented and $M_a$ is
a finite abelian group \citep[Tag~09Z7]{Stacks}.
Decompose $M_a$ into cyclic prime-power groups. Exactness
and base-change compatibility of finite pushforward
\citep[Tags~03QP and~0959]{Stacks} show that the cyclic
test gives surjectivity on $H^1$ for the displayed target.
The monomorphism transfer in SGA~4, Expos\'e~XII,
Corollary~6.6(ii), gives it for $\mathcal F$.
Finally, every torsion abelian sheaf is a filtered colimit
of constructible ones \citep[Tag~03SA]{Stacks}, and
cohomology on $X$ and $Z$ commutes with these colimits.
Thus (2) follows for every torsion sheaf.
\end{proof}

\section{Henselized covers and their intersections}
\label{section-henselized-covers}

The affine comparison theorem suggests covering a pair by affine
henselizations and applying descent. Such a cover exists, but its
intersections can lose the degree-zero comparison property.
A $v$-cover means a map for which a map from any valuation spectrum
lifts after a faithfully flat extension of valuation rings.
For an arc-cover the test uses valuation rings of rank at most one.

\begin{proposition}[A cover by affine henselian pairs]
\label{proposition-henselized-affine-cover}
Let $X$ be quasi-compact and quasi-separated, and let $Z\hookrightarrow X$
be closed. Assume $(H_0)$. Choose finitely many affine opens
$U_a=\Spec A_a$ whose union contains $Z$, and write
$Z\cap U_a=\Spec(A_a/I_a)$. Then
\[
 W=\coprod_a\Spec (A_a)^h_{I_a}\longrightarrow X
\]
is an fpqc cover and a $v$-cover. Each summand, together with its inverse
image of $Z$, is an affine henselian pair. For every torsion abelian
\'etale sheaf $\mathcal F$ on $X$, the augmented \v Cech diagram of this
cover computes $R\Gamma(X,\mathcal F)$.
\end{proposition}
\begin{proof}
Every nonempty closed subset $T\subset X$ meets $Z$. Otherwise the
\'etale sheaf represented by $X\setminus T$ would have a section on
$Z$ and none on $X$, contrary to $(H_0)$. Applying this to
$\overline{\{x\}}$ shows that each $x\in X$ specializes to a point of
$Z$. Since opens are stable under generalization, the $U_a$ cover $X$.

The henselization map $A_a\to(A_a)^h_{I_a}$ is ind-\'etale and flat,
and induces an isomorphism modulo $I_a$
\citep[Tag~0AGU]{Stacks}. A point $z\in Z\cap U_a$ therefore lifts to
the henselization. If $x$ specializes to $z$, flatness lifts this
generalization as well \citep[Tag~03HV]{Stacks}. Thus $W\to X$ is
surjective. Its summands are affine over the $U_a$, and each $U_a\to X$
is quasi-compact because $X$ is quasi-separated. The morphism is flat
and quasi-compact, so it is fpqc.

For the valuative assertion, base change to a valuation ring $V$ and
choose a point $y\in W_V$ over its closed point. Flatness gives a
generalization $\eta'$ of $y$ over the generic point of $\Spec V$.
Let $T$ be the reduced closure of $\eta'$ in $W_V$. The local domain
$\mathcal O_{T,y}$ contains $V$ and has fraction field
$\kappa(\eta')$. There is a valuation ring $V'$ of this field
dominating $\mathcal O_{T,y}$ \citep[Tag~00IA]{Stacks}. The map
$V\to V'$ is injective and local. It is flat because a torsion-free
module over a valuation ring is flat, and it is faithfully flat
because it is local. The resulting map $\Spec V'\to W_V$ is the
lift required for a $v$-cover.

Torsion \'etale cohomology satisfies $v$-descent by
\citet[Lemma~5.1 and Proposition~5.2]{BhattMathew2021}; their
Theorem~5.4 gives arc-descent as well. Apply the affine-base statement
on affine opens of $X$, with the restricted sheaf $\mathcal F$.
Ordinary \'etale descent glues the resulting equivalences, yielding
the asserted comparison with the totalization of the \v Cech diagram.
\end{proof}

Failure of henselianity for tensor products already occurs in
Moret-Bailly's example \citep[Tag~0FWU]{Stacks}. The following
proposition realizes such a failure in a \v Cech intersection of
the preceding cover and identifies a component lost under henselization.

\begin{proposition}[A \v Cech intersection that loses $(H_0)$]
\label{proposition-henselized-cech-obstruction}
Let $k$ be a field of characteristic zero and set
\[
 A=k[[x,t]],\qquad X=\Spec A,\qquad Z=V(t),\qquad
 B=(A[1/x])^h_{(t)},\qquad C=B\otimes_A B.
\]
The pair $(X,Z)$ satisfies $(H_0)$, but
\[
 \Gamma(\Spec C,\underline{\{0,1\}})
 \longrightarrow
 \Gamma(\Spec(C/tC),\underline{\{0,1\}})
\]
is not injective. The scheme $\Spec C$ is a clopen summand of the
first \v Cech intersection of the cover in
Proposition~\ref{proposition-henselized-affine-cover} associated with
$\{X,D(x)\}$. Moreover,
$\Spec C^h_{(t)}\to\Spec C$ is neither a $v$-cover nor an arc-cover.
\end{proposition}
\begin{proof}
The ring $A$ is $t$-adically complete, so its pair with $(t)$ is
henselian. Proposition~\ref{proposition-known-henselian-criteria}
gives $(H_0)$. Since $A[1/x]/tA[1/x]=k((x))$, the henselian ring
$B$ is local. Every element outside $(t)$ becomes a unit, and the
universal property identifies $B$ with the ordinary henselization
of the discrete valuation ring $A_{(t)}$. In particular $B$ is a
domain and its fraction field is separable algebraic over
$K=\Frac A$.

Hensel's lemma supplies $u\in tB$ with $u^2-u=t/x$. Write
$u_1=u\otimes1$ and $u_2=1\otimes u$. The element
$d=2u_1-1$ is a unit of $C$, since it is the image of the unit
$2u-1$ of $B$. Subtracting the two quadratic equations gives
\[
 (u_1-u_2)^2=d(u_1-u_2),\qquad
 e=\frac{u_1-u_2}{d},\qquad e^2=e.
\]
Both $u_i$ lie in $tC$, so $e$ reduces to zero modulo $tC$.

The discriminant $(x+4t)/x$ is not a square in $K$: its valuation
at the height-one prime $(x+4t)$ is one. Thus $K(u)/K$ is a
quadratic extension whose other embedding sends $u$ to $1-u$.
Choose an embedding $\Frac B\hookrightarrow\overline K$, and
extend the nontrivial automorphism of $K(u)/K$ to $\overline K$.
The resulting pair of embeddings gives a map $C\to\overline K$
under which $e$ maps to $1$. Thus $e\ne0$. Multiplication
$C\to B$ takes $e$ to $0$, so $e\ne1$ also.

The nonempty clopen component $\Spec(eC)$ is disjoint from $V(t)$.
Its characteristic function and the zero function are distinct
sections of the constant two-element sheaf with the same restriction
to $V(t)$. This proves noninjectivity. For the redundant affine cover
$\{X,D(x)\}$, the henselized cover is
$X\amalg\Spec B\to X$, since $A$ is already henselian along $t$.
Its self-intersection contains $\Spec C$ as a clopen summand.

Finally, an idempotent of a henselian pair that reduces to zero is
zero. Hence $e$ maps to zero in $C^h_{(t)}$, and its nonempty component
has no preimage. A field-valued point on that component cannot lift
after any extension of its field. The valuative criteria for both
topologies therefore fail. Henselizing the intersection changes the
descent diagram by a map which is not a cover.
\end{proof}

\section{The coefficient hypothesis}
\label{section-coefficient-hypothesis}

There are two distinct limitations to a comparison claim: degree zero
must be tested for all sheaves of sets, and the higher-degree theorem
requires a specified coefficient class. The following examples
separate these limitations.

\begin{example}[A single torsion sheaf]
\label{example-one-sheaf-kummer}
Let $X=\Spec\mathbb C[s,s^{-1}]$, let $Z=\{s=1\}$, and let
$n>1$. Restriction identifies the groups of sections of $\mu_n$, but
\[
 H^1(X,\mu_n)\cong\ZZ/n\ZZ,\qquad H^1(Z,\mu_n)=0.
\]
\end{example}
\begin{proof}
Both schemes are connected and all $n$th roots of unity are in
$\mathbb C$, so their groups of sections are both $\mu_n(\mathbb C)$.
The group $H^1(X,\mu_n)$ and its generator, the cover
$r^n=s$, are precisely \citet[Tag~0A44]{Stacks} with
$k=\mathbb C$. The closed point is strictly local, so
$H^1(Z,\mu_n)=0$ by \citet[Tag~03QO]{Stacks}.
\end{proof}

\subsection{Constant integers on a nodal closed fibre}

The following example makes explicit the nodal construction of
K.~\v{C}esnavi\v{c}ius reported by
\citet[Example~3.1]{AHHR2024}. The normalization also determines the
whole degree-one group.

\begin{proposition}[A constant coefficient obstruction]
\label{proposition-nodal-integer-counterexample}
Put
\[
 f=y^2-x^2(x+1),\qquad
 A=\varprojlim_{r\geq1}\mathbb C[x,y]/(f^r),\qquad
 X=\Spec A,\qquad Z=V(f).
\]
Then $(A,fA)$ is a Noetherian henselian pair and $X$ is regular and
integral. The pair $(X,Z)$ satisfies $(H_0)$, whereas
\[
 H^1(X,\underline{\ZZ})=0,
 \qquad H^1(Z,\underline{\ZZ})\cong\ZZ.
\]
For this same pair, comparison holds in every degree for every
torsion abelian \'etale sheaf.
\end{proposition}
\begin{proof}
The completion $A$ is Noetherian and has quotient
$A/fA=\mathbb C[x,y]/(f)$. Since $\mathbb C[x,y]$ is a regular
G-ring, its completion map is regular
\citep[Tag~0AH2]{Stacks}. Flat ascent from regular local rings with
regular fibres makes $A$ regular \citep[Tag~031E]{Stacks}.
Completeness makes $(A,fA)$ henselian
\citep[Tag~0ALJ]{Stacks}, and
Proposition~\ref{proposition-known-henselian-criteria} gives $(H_0)$
and all the asserted torsion comparisons.

The polynomial $x^2(x+1)$ is not a square in $\mathbb C(x)$, since
its valuation at $x=-1$ is odd. Thus $f$ is irreducible and $Z$ is
integral. Henselian idempotent lifting then makes $X$ connected.
A regular Noetherian scheme is normal; its finitely many irreducible
components are disjoint, because each local ring is a domain.
They are therefore clopen, and connectedness makes $X$ integral.

For an integral normal Noetherian scheme $T$, the established
vanishing theorem SGA~4, Expos\'e~IX, Proposition~3.6(ii), gives
$H^1(T,\underline{\ZZ})=0$ \citep{SGA4}; normal schemes are
geometrically unibranch. Apply this to $X$ and to
$\mathbb A^1_{\mathbb C}$. The nodal mechanism also appears
in Expos\'e~XII, \S2, pp.~80--81. We compute the normalization
for the displayed polynomial to fix the group and its generator.

The normalization of $Z$ is
\[
 \nu:\mathbb A^1_{\mathbb C}\longrightarrow Z,
 \qquad z\longmapsto(z^2-1,z(z^2-1)).
\]
Indeed $z^2=x+1$ proves integrality, while $z=y/x$ on $D(x)$
proves birationality. The target has only one singular point,
$o=(0,0)$, and its two preimages are $z=1,-1$. The normalization
is an isomorphism away from $o$. If $a:\{o\}\hookrightarrow Z$,
the diagonal and the difference of the two branch values give an
exact sequence of \'etale abelian sheaves
\[
 0\longrightarrow\underline{\ZZ}_Z
 \longrightarrow\nu_*\underline{\ZZ}_{\mathbb A^1}
 \longrightarrow a_*\underline{\ZZ}_{\{o\}}
 \longrightarrow0.
\]
Off $o$ the first map is an isomorphism; at a geometric point over
$o$ the sequence is $0\to\ZZ\to\ZZ^2\to\ZZ\to0$. This proves
exactness on all geometric stalks. Finite direct image is exact,
and its cohomology is the cohomology on the source
\citep[Tag~03QP]{Stacks}. The global difference map
$\ZZ=H^0(\mathbb A^1,\underline{\ZZ})\to
H^0(\{o\},\underline{\ZZ})=\ZZ$ is zero. The long exact sequence,
with $H^1(\mathbb A^1,\underline{\ZZ})=0$, gives
$H^1(Z,\underline{\ZZ})\cong\ZZ$. Constant sheaves pull back to
constant sheaves, so these are precisely the two groups in the
restriction comparison.
The image of $1\in H^0(\{o\},\underline{\ZZ})$ under the
connecting homomorphism is a generator of $H^1(Z,\underline{\ZZ})$.
\end{proof}

\subsection{The inverse image of an additive structure sheaf}

An earlier characteristic-zero example of structure-sheaf
nonvanishing on an affine henselian scheme is due to
\citet{deJong2018}; its interpretation on the small \'etale site
is explained by \citet[Lemma~2.5, Remark~2.6 and the paragraph after
Theorem~2.7]{Devadas2025}.
The relation of the small \'etale site of the closed fibre to the
henselian \'etale site is established in
\citet[Proposition~5.3.3]{Devadas2026}.
The next example uses the nonvanishing class of
\citet[Definition~1.3 and Theorem~3.2]{GongyoKatoUchiba2026}.
Its translation to the small \'etale sites requires keeping inverse
image distinct from tensor-product pullback of modules.

\begin{proposition}[An additive coefficient obstruction]
\label{proposition-additive-inverse-image-counterexample}
Let $R$ be a henselian discrete valuation ring of characteristic zero with uniformizer $t$ and residue field $k$. Let $B=(R[x])^h_{(t)}$, $X=\Spec B$, and
$i:Z=\Spec(B/tB)\hookrightarrow X$. Then
$Z\cong\mathbb A^1_k$ and $(X,Z)$ satisfies $(H_0)$.
For the additive \'etale sheaf $\OO_X$ one has
\[
 H^1(X,\OO_X)=0,
 \qquad H^1(Z,i^{-1}\OO_X)\ne0.
\]
Here $i^{-1}\OO_X$ is an inverse image of abelian sheaves on the
small \'etale sites.
\end{proposition}
\begin{proof}
The pair $(B,tB)$ is henselian, so
Proposition~\ref{proposition-known-henselian-criteria} gives $(H_0)$.
Quasi-coherent \'etale/Zariski comparison on the affine scheme $X$
gives $H^1(X,\OO_X)=0$ \citep[Tag~03P2]{Stacks}.

For $g=x,x-1,x(x-1)$, set
\[
 E_g=(R[x,1/g])^h_{(t)},\qquad U_g=D(g)\subset Z.
\]
The universal property of henselization identifies
$E_g\cong(B[1/g])^h_{(t)}$. Thus
$p_g:\Spec E_g\to X$ is ind-\'etale, and its closed fibre is
$U_g$. The canonical morphism
$p_g^{-1}\OO_X\to\OO_{\Spec E_g}$ is an isomorphism. To see this
on a geometric stalk, write $E_g$ as a filtered colimit of \'etale
$B$-algebras. The corresponding strict localizations at each finite
stage identify with the strict localization of $B$ at the image
geometric point. Finite presentation of \'etale neighborhoods
identifies their filtered colimit with the strict localization of
$E_g$. Hence the canonical morphism is an isomorphism on every
geometric stalk.

Let $j_g:U_g\hookrightarrow\Spec E_g$ be the closed immersion.
The equality $p_gj_g=i|_{U_g}$ and degree-zero comparison for
$(E_g,tE_g)$ now give, compatibly with restriction,
\[
 \Gamma(U_g,i^{-1}\OO_X)
 =\Gamma(U_g,j_g^{-1}\OO_{\Spec E_g})=E_g.
\]
Since $U_x$ and $U_{x-1}$ cover $Z$, their Mayer--Vietoris sequence
therefore gives an injection
\[
 \frac{E_{x(x-1)}}{\operatorname{im}E_x+\operatorname{im}E_{x-1}}
 \lhook\joinrel\longrightarrow H^1(Z,i^{-1}\OO_X).
\]

In $E_{x(x-1)}$, Hensel's lemma defines the element
\[
 c=1+2w,\qquad
 w^2+w=\frac{t}{x(x-1)},\qquad w\equiv0\pmod t.
\]
On the henselian affine line over $R$, the structure sheaf has
sections $E_g$ on these same opens. The displayed quotient is
therefore the two-open \v Cech quotient in
\citet[Definition~1.3]{GongyoKatoUchiba2026}. Their Theorem~3.2,
applied to the nonzero parameter $t$ in the characteristic-zero
henselian discrete valuation ring $R$, says that the class of $c$
has nonzero image in the cohomology of that henselian scheme.
In particular its quotient class is nonzero. The preceding
injection gives $H^1(Z,i^{-1}\OO_X)\ne0$ as required.
\end{proof}

\section{Punctured completion and nonabelian comparison}
\label{section-punctured-and-nonabelian-comparison}

Closed-fibre comparison and punctured-completion comparison have
different target schemes. The latter is the Fujiwara--Gabber theorem;
the following form is \citet[Theorem~6.11]{BhattMathew2021}.

\begin{theorem}[Fujiwara--Gabber]
\label{theorem-punctured-henselian-completion}
Let $(A,I)$ be a henselian pair with $I$ finitely generated. Put
\[
 \widehat A=\varprojlim_r A/I^r,\quad
 U=\Spec A\setminus V(I),\quad
 \widehat U=\Spec\widehat A\setminus V(I\widehat A),
\]
and let $p:\widehat U\to U$ be the natural map. For every torsion
abelian \'etale sheaf $\mathcal G$ on $U$, restriction gives
\[
 R\Gamma(U,\mathcal G)
 \simeq R\Gamma(\widehat U,p^{-1}\mathcal G).
\]
There is no Noetherian or common torsion-exponent hypothesis.
\end{theorem}

The historical remark after Theorem~6.11 of
\citet{BhattMathew2021} attributes the Noetherian predecessor to
Fujiwara and the extension to arbitrary rings to Gabber.

\subsection{Torsion sheaves of spaces}

A space is $\pi$-finite if it has finitely many connected components,
finite homotopy groups at every base point, and no nonzero homotopy
groups in sufficiently high degrees. For a quasi-compact
quasi-separated scheme, a constructible sheaf of spaces is locally
constant with $\pi$-finite values on the strata of a finite
stratification by quasi-compact quasi-separated locally closed
subschemes. A \emph{torsion sheaf of spaces} here means a truncated
sheaf that is a filtered colimit of such constructible sheaves,
as in \citet[Definition~1.9]{HHW2024}.
For an open subscheme of an affine scheme which need not be
quasi-compact, the same term will mean a truncated sheaf whose
restriction to each quasi-compact open satisfies this definition.

The two comparison theorems have the following established
nonabelian forms \citep[Corollaries~2.34 and~2.36, p.~24 of the published version]{HHW2024}.
Write $\widehat\Pi^{\et}_\infty(T)$ for the profinite \'etale
homotopy type of $T$.

\begin{theorem}[Haine--Holzschuh--Wolf]
\label{theorem-known-nonabelian-henselian-comparisons}
\begin{enumerate}
\item Let $(A,I)$ be a henselian pair, let $Y$ be proper over $A$,
and write $i:Y_0=Y\times_A A/I\hookrightarrow Y$. For every
torsion sheaf of spaces $\mathcal E$ on $Y_{\et}$, restriction is
an equivalence of section spaces
\[
 \Gamma_{\et}(Y,\mathcal E)
 \simeq\Gamma_{\et}(Y_0,i^{-1}\mathcal E).
\]
Moreover,
$\widehat\Pi^{\et}_\infty(Y_0)\to
\widehat\Pi^{\et}_\infty(Y)$ is an equivalence.
This includes $Y=\Spec A$.
\item Let $(A,I)$ be a henselian pair with $I$ finitely generated,
and let $U\subset\Spec A$ be any open containing
$\Spec A\setminus V(I)$. Put
$\widehat U=U\times_A\widehat A$, where $\widehat A$ is the
$I$-adic completion, and let $p:\widehat U\to U$ be the projection.
Every torsion sheaf of spaces $\mathcal E$ on $U_{\et}$ satisfies
\[
 \Gamma_{\et}(U,\mathcal E)
 \simeq\Gamma_{\et}(\widehat U,p^{-1}\mathcal E),
\]
and
$\widehat\Pi^{\et}_\infty(\widehat U)\to
\widehat\Pi^{\et}_\infty(U)$ is an equivalence.
\end{enumerate}
\end{theorem}

The arbitrary-open formulation in (2) follows from the
quasi-compact case by descent. Indeed, $D(I)=\Spec A\setminus V(I)$
is quasi-compact. The opens $D(I)\cup V$, with $V$ ranging through
quasi-compact opens contained in $U$, cover $U$. Every finite
intersection of these opens is again quasi-compact, since $\Spec A$
is quasi-separated, and contains $D(I)$. Apply Corollary~2.36 of
\citet{HHW2024} on these opens and their finite intersections;
descent for section spaces then gives the equivalence on $U$.
This also specifies the meaning of the coefficient condition when
$U$ is not quasi-compact.

The profinite conclusions follow directly from the section-space
equivalences by applying them to every constant $\pi$-finite space. The
resulting mapping spaces are the functors represented by the two
profinite \'etale homotopy types, so they identify those pro-objects.

\section{Scope and the remaining obstruction}

The unrestricted torsion implication asked in SGA~4 is false by
Theorem~B. Theorem~A establishes it for the stated separated
finite-type schemes over Noetherian bases with $(H_0)$, and identifies
the proper horizontal part responsible for that conclusion.
The affine, proper and completion comparisons used along the way
are the credited theorems stated above.

For a pair outside these positive classes, degree-zero comparison
still gives full faithfulness and injectivity on $H^1$.
Proposition~\ref{proposition-supported-cohomology-obstruction}
identifies the exact additional requirement: the vanishing of
$H^q(X,j_!\mathcal G)$ for all torsion $\mathcal G$ and $q\geq2$.
Proposition~\ref{proposition-cyclic-torsor-test} isolates its first
step by finite cyclic torsors. These reductions alone do not prove
the vanishing. The double shows that it can fail.

The counterexample uses a nonseparated gluing and a
non-Noetherian local ring. The finite-type result requires the closed
subscheme to be cut out by an ideal of the affine base.
The reductions below prove comparison for Noetherian pairs of
dimension at most one and reduce any Noetherian failure to an
integral non-Jacobson closed pair of dimension at least two with a
proper nonaffine closed subscheme. With quasi-compactness and affine
diagonal, they reduce comparison to a finite range of constructible
surjectivity tests. For Noetherian schemes the tests can be restricted
to constant cyclic coefficients on integral finite schemes generically
\'etale over their reduced closed images. A first failure is witnessed
by an injective, nonsurjective constant-coefficient map on a finite
surjective generically \'etale cover of a minimal integral closed pair.
They do not settle the general separated or
Noetherian implication. The following two examples distinguish the
closed-point hypothesis from $(H_0)$.

\begin{example}[The two degree-zero boundary tests]
\label{example-henselian-boundary-tests}
Let $(R,\mathfrak m)$ be a henselian discrete valuation ring with
fraction field $K$, let $X=\Spec K$, and let
$Z=X\times_{\Spec R}\Spec(R/\mathfrak m)$. Then $X$ is nonempty
and $Z$ is empty; the condition that every closed point of $X$ lie
in $Z$ fails, and restriction of sections need not be bijective.
Conversely, let $A=\mathbf Q[t]_{(t)}$, $I=(t)$, $X=\Spec A$ and
$Z=\Spec(A/I)$. Every closed point of $X$ lies in $Z$, but the
finite \'etale $A$-algebra $A[v]/(v^2-v-t)$ has exactly two sections
after reduction to $A/I$ and no section over $A$. Thus the
closed-point condition alone does not imply $(H_0)$.
\end{example}
\begin{proof}
In the first example, a uniformizer becomes invertible on $X$, so
the special fibre is empty. The constant two-element sheaf has
two sections on the connected nonempty scheme $X$ and one on the
empty scheme. In the second example $A$ is local with closed point
defined by $(t)$. The displayed monic quadratic has discriminant
$1+4t$, a unit of $A$, so its algebra is finite \'etale. Modulo $t$
it has precisely the two roots zero and one. A section over $A$
would give a root in $\mathbf Q(t)$ and hence a square root of
$1+4t$ there. Its order at $t=-1/4$ is one, whereas the order of a
square is even. Thus no such section exists. Applying $(H_0)$ to
the sheaf represented by this finite \'etale scheme gives the last
assertion.
\end{proof}

\subsection*{Noetherian reductions and a finite-degree test}

Write \(C(X,Z)\) for comparison in every degree for every torsion
abelian \'etale sheaf on \(X\). The following deductions use the
affine-closed-fibre assertion of
Corollary~\ref{corollary-proper-or-affine-closed-fibre}(2)
and the cited standard results; the arbitrary closed immersion
\(Z\hookrightarrow X\) need not be a fibre over a chosen affine base.

\begin{lemma}[Finite inheritance and descent for closed covers]
\label{lemma-henselian-finite-closed-descent}
Let \(Z\hookrightarrow X\) be a closed immersion.
Both \((H_0)\) and \(C(X,Z)\) are inherited by the pair
\((Y,Y\times_X Z)\) for every finite morphism \(Y\to X\).
Moreover, suppose \(C_1,\ldots,C_m\) are closed subschemes whose
underlying spaces cover \(X\). Put
\(C_J=\bigcap_{j\in J}C_j\) and \(Z_J=Z\times_XC_J\).
If \(C(C_J,Z_J)\) holds for every nonempty
\(J\subseteq\{1,\ldots,m\}\), then \(C(X,Z)\) holds.
\end{lemma}
\begin{proof}
For a finite map \(f:Y\to X\), write \(g:Y\times_X Z\to Z\)
and \(j:Y\times_X Z\to Y\) for its base-change square.
Finite base change for sheaves of sets gives
\(i^{-1}f_*\mathcal G=g_*j^{-1}\mathcal G\)
\citep[Tag~0959]{Stacks}. Applying \((H_0)\) to \(f_*\mathcal G\)
therefore proves finite inheritance. For abelian coefficients,
finite pushforward is exact and its geometric stalks are finite
direct sums \citep[Tag~03QP]{Stacks}; it preserves torsion and
identifies the two cohomology comparisons. This proves inheritance
of \(C\).

For the closed cover, let \(a_J:C_J\hookrightarrow X\).
For any abelian sheaf \(\mathcal F\), the augmented complex
\[
0\longrightarrow\mathcal F\longrightarrow
 \bigoplus_{|J|=1}(a_J)_*\mathcal F|_{C_J}
 \longrightarrow
 \bigoplus_{|J|=2}(a_J)_*\mathcal F|_{C_J}
 \longrightarrow\cdots
\]
is exact: at a geometric point its stalk is the augmented
cochain complex of the simplex on the nonempty set of covering
members containing that point. Resolving this finite complex and
using exactness of closed pushforward gives
\[
E_1^{p,q}=
 \bigoplus_{|J|=p+1}H^q(C_J,\mathcal F|_{C_J})
 \ \Longrightarrow\ H^{p+q}(X,\mathcal F),
 \qquad 0\le p<m.
\]
Finite base change identifies its restriction to \(Z\) with the
analogous spectral sequence for the closed cover by the \(Z_j\).
For torsion \(\mathcal F\), the assumed comparisons identify every
\(E_1\)-term, hence every abutment. This uses all finite
intersections, including the possibly nonreduced ones.
\end{proof}

\begin{proposition}[Noetherian component and counterexample reductions]
\label{proposition-henselian-noetherian-reductions}
Let \(X\) be Noetherian, with no separatedness assumption, and let
\(Z\hookrightarrow X\) satisfy \((H_0)\).
\begin{enumerate}
\item If \(Z\times_X C\) is affine for every irreducible component
\(C\) of \(X_{\mathrm{red}}\) not contained in \(|Z|\), then \(C(X,Z)\).
\item In particular \(C(X,Z)\) holds if \(\dim X\le1\), or if \(X\)
is Jacobson.
\item If \(C(X,Z)\) fails, there is an integral reduced closed
subscheme \(Y\subseteq X\) such that, for \(W=Z\times_XY\),
the pair \((Y,W)\) satisfies \((H_0)\) and fails \(C(Y,W)\).
Here \(W\) is nonempty, proper and nonaffine,
\(\dim Y\ge2\), and \(Y\) is not Jacobson.
\end{enumerate}
\end{proposition}
\begin{proof}
Every nonempty closed subset of \(X\) meets \(Z\): otherwise its
open complement represents a sheaf with a section on \(Z\) and
none on \(X\). In particular every closed point lies in \(Z\).

Cover \(X\) by its finitely many reduced irreducible components
\(C_1,\ldots,C_m\). If some \(C_j\) is contained in \(|Z|\),
reducedness makes \(C_j\to X\) factor through \(Z\).
Every intersection involving \(C_j\) then has \(Z_J=C_J\).
Otherwise \(Z_J\) is closed in an affine \(Z\times_XC_j\) and is
affine. The preceding lemma transfers \((H_0)\) to
\((C_J,Z_J)\). Every such \(C_J\) is Noetherian, hence
quasi-separated, so
Corollary~\ref{corollary-proper-or-affine-closed-fibre}(2)
gives its comparison. Closed-cover descent proves (1).

If \(\dim X\le1\), the proper closed subscheme \(Z\times_XC\)
of a noncontained integral component has dimension zero.
A zero-dimensional Noetherian scheme is a finite disjoint union
of spectra of Artinian local rings and is affine
\citep[Tag~0AAX]{Stacks}. This proves the first case of (2).
If \(X\) is Jacobson, its closed points are dense, so
\(|Z|=|X|\). Topological invariance then gives comparison, even
for arbitrary abelian coefficients \citep[Tag~03SI]{Stacks}.

For (3), topological invariance first transfers a failure to
\(X_{\mathrm{red}}\). Among the closed subsets whose reduced
closed schemes still fail comparison with their inverse images
of \(Z\), choose a minimal one; Noetherianity permits this choice.
Call its reduced scheme \(Y\). Finite inheritance gives
\((H_0)\) for \((Y,W)\).
If \(Y\) were reducible, every component and the reduction of
every finite component intersection would be a proper closed
subset, hence would satisfy comparison by minimality.
Topological invariance restores comparison on the intersections
before reduction. Closed-cover descent would give comparison
on \(Y\), a contradiction. Thus \(Y\) is integral.
The initial closed-subset argument gives \(W\ne\varnothing\).
Full support of \(W\) would give comparison by topological
invariance, and affineness of \(W\) would give it by the cited
affine-closed-fibre corollary. Finally (2) rules out
\(\dim Y\le1\) and a Jacobson \(Y\).
\end{proof}

\begin{proposition}[A finite-range constructible-surjectivity criterion]
\label{proposition-henselian-finite-degree-criterion}
Let \(X\) be a quasi-compact scheme with affine diagonal, covered
by \(r\ge1\) affine opens, and let \(Z\hookrightarrow X\)
satisfy \((H_0)\). The following are equivalent:
\begin{enumerate}
\item \(C(X,Z)\).
\item For every \(n\ge2\) and every injective sheaf
\(\mathcal I\) of \(\ZZ/n\ZZ\)-modules on \(X_{\et}\),
\[
 H^p(Z,i^{-1}\mathcal I)=0\qquad(1\le p<r).
\]
\item For every constructible torsion abelian sheaf
\(\mathcal F\) on \(X\), restriction
\(H^p(X,\mathcal F)\to H^p(Z,i^{-1}\mathcal F)\)
is surjective for \(1\le p<r\).
\end{enumerate}
For \(r=1\) the last two conditions are empty.
For \(r=2\), constructible degree-one surjectivity suffices.
If comparison fails, both a constructible nonsurjectivity witness
and a restricted-injective nonvanishing witness occur in this
finite range, possibly in different degrees.
\end{proposition}
\begin{proof}
Cohomology of sheaves of \(\ZZ/n\ZZ\)-modules agrees with
cohomology of their underlying abelian sheaves
\citep[Tag~03FD]{Stacks}. Consequently (1) gives (2), and it
plainly gives (3).

Assume (3), and fix \(n,\mathcal I,p\) as in (2).
The scheme \(X\) is quasi-compact and quasi-separated.
Since \(\ZZ/n\ZZ\) is Noetherian, write
\(\mathcal I=\varinjlim_\lambda\mathcal F_\lambda\) with
constructible \(\ZZ/n\ZZ\)-module sheaves
\citep[Tag~03SA]{Stacks}.
Inverse image preserves this colimit, and cohomology on the
quasi-compact quasi-separated scheme \(Z\) commutes with it
\citep[Tag~03Q5]{Stacks}.
Any class in \(H^p(Z,i^{-1}\mathcal I)\) therefore comes from
some \(H^p(Z,i^{-1}\mathcal F_\lambda)\).
By (3) it lifts to \(H^p(X,\mathcal F_\lambda)\);
its image in \(H^p(X,\mathcal I)\) is zero by injectivity,
so its original image on \(Z\) is zero. No monomorphism
\(\mathcal F_\lambda\to\mathcal I\) is required. This proves (2).

Assume (2), and resolve a sheaf \(\mathcal F\) killed by \(n\)
by injective \(\ZZ/n\ZZ\)-module sheaves \(\mathcal I^\bullet\).
The injective-restriction bound
\citep[Tag~0A51]{Stacks} gives
\[
 H^p(Z,i^{-1}\mathcal I^a)=0\qquad(p\ge r).
\]
Together with (2), this makes every \(i^{-1}\mathcal I^a\)
acyclic on \(Z\). Exactness of inverse image makes the restricted
complex an acyclic resolution of \(i^{-1}\mathcal F\).
Condition \((H_0)\) identifies the complexes
\(\Gamma(X,\mathcal I^\bullet)\) and
\(\Gamma(Z,i^{-1}\mathcal I^\bullet)\), hence their cohomology.
An arbitrary torsion sheaf is the filtered colimit of its
subsheaves killed by \(m!\). Applying Tag~03Q5 on both \(X\)
and \(Z\) proves (1) for all torsion sheaves.
The final witness assertion is the contrapositive.
\end{proof}

The obstruction in this last proposition is a finite complex.
For an affine cover \(X=\bigcup_{a=1}^rU_a\) and an injective
\(\ZZ/n\ZZ\)-module sheaf \(\mathcal I\), put
\[
 C_Z^p(\mathcal I)=
 \prod_{a_0<\cdots<a_p}
 \Gamma\!\left(Z\cap U_{a_0}\cap\cdots\cap U_{a_p},
                  i^{-1}\mathcal I\right),
 \qquad 0\le p<r,
\]
with alternating restriction differentials.
Affine diagonal makes every indicated open intersection affine.
Restriction of an injective module sheaf to an \'etale open
remains injective \citep[Tag~03F3]{Stacks}; the affine case of
Tag~0A51 makes its subsequent restriction to the closed
intersection acyclic. The \v Cech-to-cohomology spectral sequence
therefore gives
\(H^p(C_Z^\bullet(\mathcal I))=H^p(Z,i^{-1}\mathcal I)\).
Condition \((H_0)\) identifies \(\Gamma(X,\mathcal I)\) with
the degree-zero kernel. Exactness of the augmented complex in
positive degrees, for every \(n,\mathcal I\), is thus equivalent
to the full comparison. These arguments give the bound and
the criterion; they do not deduce that positive-degree exactness
from \((H_0)\) alone.

\subsection*{Constant cyclic tests on integral finite schemes}

\begin{proposition}[Integral finite tests with constant cyclic coefficients]
\label{proposition-henselian-integral-cyclic-criterion}
Let $X$ be Noetherian with affine diagonal, let $Z\hookrightarrow X$
satisfy $(H_0)$, and choose an affine open cover of $X$ with $r\ge1$ members.
Then $C(X,Z)$ is equivalent to the following condition: for every finite
morphism $f:Y\to X$ with $Y$ integral, which is finite \'etale over a
nonempty open of its reduced closed image, every $n\ge2$, and every
$1\le q<r$, the map
\[
 H^q(Y,\underline{\ZZ/n})\longrightarrow
 H^q(Y\times_X Z,\underline{\ZZ/n})
\]
is surjective. The image of $f$ need not be all of $X$.
For $r=1$ the condition is empty.
\end{proposition}
\begin{proof}
Finite inheritance in Lemma~\ref{lemma-henselian-finite-closed-descent}
proves necessity. For sufficiency fix $n\ge2$ and put $\Lambda=\ZZ/n$.
We prove comparison for every sheaf of $\Lambda$-modules on $X$ in
degrees $0,\ldots,q$, successively for $q<r$. Degree zero is $(H_0)$.

Suppose comparison is known in all degrees below $q$, for every such
sheaf. It first implies injectivity in degree $q$ for every sheaf $F$.
Embed $F$ in an injective sheaf $I$ of $\Lambda$-modules and put $Q=I/F$.
A class in $H^q(X,F)$ comes from $\eta\in H^{q-1}(X,Q)$, because
$H^q(X,I)=0$. If its restriction vanishes, then $\eta|_Z$ comes from
$H^{q-1}(Z,i^{-1}I)$. Surjectivity for $I$ in degree $q-1$ lifts that
class to $X$, and injectivity for $Q$ in the same degree shows that its
image equals $\eta$. The original connecting class is therefore zero.
This argument includes $q=1$ and uses no injectivity or acyclicity of
$i^{-1}I$.

Now let $F$ be constructible. The Noetherian embedding lemma,
\citet[Lemma~59.74.3(3), Tag~09Z6, including its final assertion]{Stacks},
gives a $\Lambda$-linear exact sequence
\[
 0\longrightarrow F\longrightarrow G\longrightarrow Q\longrightarrow0,
 \qquad G=\bigoplus_j(f_j)_*\underline{M_j},
\]
where each $M_j$ is a finite $\Lambda$-module, and each $f_j:Y_j\to X$
has precisely the integral finite and generic \'etaleness properties
in the statement. This result does not assume that normalizations are
finite: its proof descends the required maps from an integral
normalization to finite integral intermediate schemes.
The three sheaves remain killed by $n$.

Each $M_j$ is a finite direct sum of cyclic groups $\ZZ/d$ with $d\mid n$.
The assumed tests, exact finite direct image and finite base change
therefore give surjectivity of comparison in degree $q$ for $G$.
Take $\gamma\in H^q(Z,i^{-1}F)$ and lift its image in
$H^q(Z,i^{-1}G)$ to $\eta\in H^q(X,G)$. The image of $\eta$ in
$H^q(X,Q)$ restricts to zero, and is zero by the degree-$q$ injectivity
already proved. Thus $\eta$ comes from some $\beta\in H^q(X,F)$.
The difference $\gamma-\beta|_Z$ is the connecting image of a class in
$H^{q-1}(Z,i^{-1}Q)$. Lift that class by the induction hypothesis and
add its connecting image to $\beta$. This gives a lift of $\gamma$.
Together with injectivity it proves comparison in degree $q$ for $F$.

Every sheaf of $\Lambda$-modules is a filtered colimit of constructible
ones, by \citet[Lemma~59.73.2(3), Tag~03SA]{Stacks}. Inverse image and
cohomology on the quasi-compact quasi-separated schemes $X,Z$ commute
with this colimit, by \citet[Lemma~59.51.4, Tag~03Q5]{Stacks}.
The assertion consequently holds for all such sheaves, completing
the degree induction. Every constructible torsion sheaf has a bounded
exponent, so Proposition~\ref{proposition-henselian-finite-degree-criterion}
now gives $C(X,Z)$ in every degree. Its proof uses the restricted-injective
bound in Tag~0A51 to close all degrees at least $r$.
Full comparison then passes to every finite $X$-scheme by
Lemma~\ref{lemma-henselian-finite-closed-descent}.
\end{proof}

\begin{corollary}[A first failure on an integral finite cover]
\label{corollary-henselian-first-integral-failure}
Let $X$ be Noetherian with affine diagonal, and let $Z\hookrightarrow X$
satisfy $(H_0)$ but fail torsion comparison. There are an integral
reduced closed subscheme $Y\subseteq X$, its closed part $W=Y\times_X Z$,
and a finite surjective morphism $T\to Y$ with $T$ integral and
generically \'etale over $Y$, such that, for some $n\ge2$ and
$1\le p<r_Y$,
\[
 H^p(T,\underline{\ZZ/n})\longrightarrow
 H^p(T\times_Y W,\underline{\ZZ/n})
\]
is injective and not surjective. Here $r_Y$ is the size of any chosen
finite affine cover of $Y$. Both $Y$ and $T$ have dimension at least
two and are not Jacobson; both closed parts are nonempty, proper and
nonaffine. No normality is asserted.
\end{corollary}
\begin{proof}
Choose $Y$ minimal among the reduced closed supports where comparison
fails, as in Proposition~\ref{proposition-henselian-noetherian-reductions}.
That proposition makes $Y$ integral and gives the stated restrictions
on $Y,W$. A closed subscheme inherits the affine-diagonal hypothesis.

Let $p$ be the first degree in which comparison on $Y$ fails for some
torsion sheaf. Degree zero is an isomorphism. The finite-degree
criterion gives $p<r_Y$, since isomorphisms in the smaller finite range
would imply full comparison. Filtered colimits show that a bounded
torsion sheaf already witnesses failure in degree $p$.
If every constant cyclic test in the preceding proposition were
surjective in that degree, its single degree-$p$ induction step, using
the already valid lower degrees, would give comparison for every
bounded torsion sheaf, and then every torsion sheaf, in degree $p$.
Hence a map $T\to Y$ in that integral finite generically \'etale family
and a constant $\ZZ/n$ give nonsurjectivity.

Lower-degree comparison transfers to all finite $Y$-schemes. The
injectivity argument at the start of the preceding proof therefore
makes this degree-$p$ map injective. Its image in $Y$ is closed. If
the reduced image $C$ were proper, the reduced scheme $T$ would factor
finitely through $C$. Minimality of $Y$ would give full comparison
on $C$, and finite inheritance would give full comparison on $T$,
a contradiction. Thus $T\to Y$ is surjective, and its generic
\'etaleness is now over a nonempty open of $Y$.

The failing pair on $T$ satisfies $(H_0)$ by finite inheritance.
Its closed part is nonempty by $(H_0)$ and proper by dominance over
the integral $Y$. An affine closed part would give comparison by
Corollary~\ref{corollary-proper-or-affine-closed-fibre}(2); the
dimension-one and Jacobson cases are excluded by
Proposition~\ref{proposition-henselian-noetherian-reductions}.
These observations give the remaining assertions.
\end{proof}

\section*{Method and records}
\emph{Who proved and wrote what.} The mathematics and text are AI-produced. GPT-6 Astra (OpenAI),
ChatGPT Pro mode, first proved the henselian-base comparison and the
constant-torsion counterexample on 19 November 2026. Another run of
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote those arguments again on
24 November 2026; the public paper was written on 29 November 2026.

\emph{Checks and revisions of the first versions.} Claude Opus~5.5 (Anthropic), at effort max, checked that public version
on 30 November 2026. GPT-6 Astra (OpenAI), ChatGPT Pro mode,
checked and extended the argument on 1 December 2026, with a separate
same-model reading of the strengthened statements and Nagata construction.
The review by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 2 December 2026
corrected the Pippi locator, specified the published Haine--Holzschuh--Wolf
numbering, and restored the order of the earlier contributions.

\emph{Reconstructions from the statements.} On 2 December 2026 a separate instance reconstructed both main theorems
from their statements before opening the present proofs. Its negative
example used a boundary variant of Nagata's corrected valuation
construction, subsequently checked by another instance. A further
whole-proof referee reading checked all twenty-five statements and
their primary dependencies. On 3 December, separate instances
reconstructed the full finite-cover formula, the supported-cohomology
and cyclic-torsor assertions, and the two degree-zero boundary tests.
The explicit four-prime Goldman domain has two separate complete
derivations, followed by a comparison of every asserted property.

\emph{The reductions.} The finite closed-cover reduction, the Noetherian component criterion,
and the finite-degree criterion were derived with the earlier arguments
available and then checked in full by a separate instance, including
their exact uses of the Stacks Project. A subsequent constant-cyclic
criterion and first-failure reduction were separately frozen and
reviewed in full. The restriction to integral finite maps generically
\'etale over their reduced closed images is a later source-aware
sharpening using Tag~09Z6; its two complete proofs received a further
exact-text comparison. These deductions are not statement-only
reconstructions.

\emph{What the checks are.} These are same-model mathematical checks, not formal verification.
The finite permutation and endpoint tests check specific gluing data
and identities. The properness and normalization arguments are
mathematical proofs. For the explicit valuation intersection, removing
the constant-residue condition or omitting any one rational slope
gives two nonunits whose sum is one; these test the decisive locality
step. The entire prime spectrum is proved, not inferred from a finite
sample of valuations.

\emph{The rewrite of 5 December, and records.} On 5 December 2026 Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract,
the opening of Section~1 and this note, and Claude Opus~5.5 (Anthropic) at effort max checked the new sentences against the statements;
no statement or proof was changed. No human has checked this paper.
Our text is dedicated to the public domain under CC0~1.0.
The supporting records are at \url{\workbenchurl} and their
permanent index at \url{\recordurl}.


\begin{thebibliography}{}
\bibitem[Grothendieck, 1964]{Grothendieck66}
A.~Grothendieck, Montpellier manuscripts, problems, cote~66,
scan~004 (numbered page~3), subject~21 (1964).
\url{https://grothendieck.umontpellier.fr/66.pdf}.

\bibitem[Grothendieck and Dieudonn\'e, 1967]{EGAIV}
A.~Grothendieck with J.~Dieudonn\'e.
\emph{Éléments de géométrie algébrique IV}, quatrième partie,
Publ. Math. IHÉS 32 (1967), 5--361, 18.5.4--18.5.16.

\bibitem[\v{C}esnavi\v{c}ius, 2013]{Cesnavicius2013}
K.~\v{C}esnavi\v{c}ius, Henselian couples and finite etale morphisms,
MathOverflow question 149231 (18 November 2013),
\url{https://mathoverflow.net/q/149231}.

\bibitem[Devadas, 2026]{Devadas2026}
S.~Devadas, Henselian schemes in positive characteristic,
\emph{J. Algebra} (2026), arXiv:2212.08644, Proposition 5.3.3.

\bibitem[Henselian comparison, 2026]{Previous}
\emph{Grothendieck's henselian comparison question: closed points,
proper components and a torsion counterexample}, Theorems A and B,
\href{https://hexagonmath.org/2612.00026v1}{hexagon:2612.00026v1}, 2026.

\bibitem[Alper et~al., 2024]{AHHR2024}
Alper, J., Hall, J., Halpern-Leistner, D., and Rydh, D. (2024).
\newblock Artin algebraization for pairs with applications to the local
  structure of stacks and {Ferrand} pushouts.
\newblock {\em Forum of Mathematics, Sigma}, 12:e20.

\bibitem[Artin et~al., 1973]{SGA4}
Artin, M., Grothendieck, A., and Verdier, J.-L., editors (1973).
\newblock {\em Th\'eorie des topos et cohomologie \'etale des sch\'emas. Tome
  3}, volume 305 of {\em Lecture Notes in Mathematics}.
\newblock Springer.

\bibitem[Bhatt and Mathew, 2021]{BhattMathew2021}
Bhatt, B. and Mathew, A. (2021).
\newblock The arc-topology.
\newblock {\em Duke Mathematical Journal}, 170(9):1899--1988.

\bibitem[de Jong, 2018]{deJong2018}
de Jong, A.~J. (2018).
\newblock No theorem {B} for henselian affine schemes.
\newblock {\em Stacks Project Blog}, 2 November 2018.
\newblock \url{https://www.math.columbia.edu/~dejong/wordpress/?p=4262}.

\bibitem[Devadas, 2025]{Devadas2025}
Devadas, S. (2025).
\newblock {GAGA} for henselian schemes.
\newblock {\em Journal of the Institute of Mathematics of Jussieu},
  24(4):1547--1589.
\newblock doi:10.1017/S147474802500009X.

\bibitem[Gongyo et~al., 2026]{GongyoKatoUchiba2026}
Gongyo, Y., Kato, F., and Uchiba, T. (2026).
\newblock Non-vanishing of the structure-sheaf cohomology of affine henselian
  schemes and henselian affinoids.
\newblock arXiv:2609.30851v2.

\bibitem[Gabber, 1994]{Gabber1994}
Gabber, O. (1994).
\newblock Affine analog of the proper base change theorem.
\newblock {\em Israel Journal of Mathematics}, 87:325--335.
\newblock Historical locator: \S5, Corollary~1, as cited in Pippi's
Remark~3 and Haine--Holzschuh--Wolf, proof of Corollary~2.34.
\newblock \url{https://doi.org/10.1007/BF02773001}.

\bibitem[Haine et~al., 2024]{HHW2024}
Haine, P.~J., Holzschuh, T., and Wolf, S. (2024).
\newblock Nonabelian basechange theorems and {\'e}tale homotopy theory.
\newblock {\em Journal of Topology}, 17(4):e70009.
\newblock Locators refer to the published 2024 version; Corollaries~2.34
and~2.36 are on p.~24.
\newblock \url{https://doi.org/10.1112/topo.70009}.

\bibitem[Hall and Rydh, 2023]{HallRydh2023}
Hall, J. and Rydh, D. (2023).
\newblock Mayer--Vietoris squares in algebraic geometry.
\newblock {\em Journal of the London Mathematical Society}, 107(5):1583--1612.

\bibitem[Nagata, 1952]{Nagata1952}
Nagata, M. (1952).
\newblock On {Krull}'s conjecture concerning valuation rings.
\newblock {\em Nagoya Mathematical Journal}, 4:29--33.

\bibitem[Nagata, 1955]{Nagata1955}
Nagata, M. (1955).
\newblock Corrections to my paper ``on {Krull}'s conjecture concerning
  valuation rings''.
\newblock {\em Nagoya Mathematical Journal}, 9:209--212.

\bibitem[Pippi, 2017]{Pippi2017}
Pippi, M. (2017).
\newblock Proper base change over henselian pairs.
\newblock arXiv:1710.01908v1.

\bibitem[{The Stacks Project Authors}, 2026]{Stacks}
{The Stacks Project Authors} (2026).
\newblock The Stacks project.


\bibitem[Gilmer, 1966]{Gilmer1966PseudoRadical}
R.~W. Gilmer, Jr., The pseudo-radical of a commutative ring.
\emph{Pacific Journal of Mathematics} \textbf{19}(2) (1966), 275--284.
Lemma~3 and Theorem~1, pp.~278--279.
\url{https://msp.org/pjm/1966/19-2/pjm-v19-n2-p10-s.pdf}.

\bibitem[Olberding, 2017]{Olberding2017ValuationTopology}
B.~Olberding, On the topology of valuation-theoretic representations
of integrally closed domains (2017), author preprint,
Examples~3.10 and~4.6. \url{https://arxiv.org/abs/1710.01774}.

\bibitem[Heinzer et~al., 2024]{HeinzerLoperOlberdingToeniskoetter2024}
W.~Heinzer, K.~A. Loper, B.~Olberding and M.~Toeniskoetter,
Connectedness and integrally closed local overrings of
two-dimensional regular local rings (2024), author preprint,
Theorem~1.2. \url{https://arxiv.org/abs/2406.10966}.

\end{thebibliography}
\end{document}